\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr,titlesec}
\usepackage[width=163mm,height=241mm,headheight=15pt,headsep=15pt,footskip=27pt,centering]{geometry}
\definecolor{ink}{HTML}{132F45}
\definecolor{sea}{HTML}{006960}
\usepackage[unicode,hyperfootnotes=false,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
    pdftitle={Exact distance of a 479,808-qubit quantum Tanner code},
    pdfauthor={Michael Gofman},pdfsubject={Finite quantum error correction},
    pdfkeywords={quantum Tanner codes, quantum LDPC codes, minimum distance, CSS codes}]{hyperref}
\titleformat{\section}{\sffamily\bfseries\large\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\sffamily\bfseries\normalsize\color{sea}}{\thesubsection}{.7em}{}
\titleformat{\paragraph}[runin]{\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{12pt plus 3pt minus 2pt}{5pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt minus 1pt}{4pt}
\titlespacing*{\paragraph}{0pt}{6pt}{0.6em}
\newcommand{\F}{\mathbb F_2}

\DeclareMathOperator{\rank}{rank}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newenvironment{tbl}{\par\smallskip\noindent\begin{minipage}{\linewidth}\centering\small}{\end{minipage}\par\smallskip}
\newtheorem*{mainthm}{Theorem}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\sffamily\bfseries\fontsize{22}{26}\selectfont\color{ink}
Exact distance of a 479,808-qubit\\quantum Tanner code\par}
\vspace{10pt}
{\large Michael Gofman\par}
{\small The Hebrew University of Jerusalem\par}
\vspace{5pt}{\small 4 January 2027\par}
\end{center}
\begingroup
\renewcommand\thefootnote{}
\footnotetext{\textit{Email.} \href{mailto:gofman@mail.huji.ac.il}{\texttt{gofman@mail.huji.ac.il}}.\enspace
\textit{Acknowledgement.} Michael Gofman orchestrated the research. ChatGPT Astra 6.3 Pro produced the proofs, code, and writing. Gemini Carbon, Gemini Neon, and Claude also contributed.}
\endgroup

\begin{abstract}
We determine the minimum distance of a quantum Tanner code on the
left--right Cayley complex of $\mathrm{PSL}_2(\mathbb F_{17})$.
Its 479,808 physical qubits encode 58,838 logical qubits.
A pair of anticommuting logical operators of weights 48 and 408
gives the upper bound. For the lower bound, we project selected
slices of a putative logical operator onto a common graph. Binary
relations among the labels force cancellation on one side, while
three disjoint projections requiring sixteen edges each would exceed
the available weight of 47. Local rank tests and incidence counts
reduce the remaining cases to finite configurations of exceptional
vertices. Exact enumeration excludes them in both Pauli sectors.
The proof is computer-assisted. We provide the two check matrices,
the logical supports and programs for the finite tests.
\end{abstract}

\pdfbookmark[1]{Introduction}{intro}
\section*{Introduction}
A nontrivial logical operator of small weight certifies an upper bound on the
distance of a quantum code. To certify equality one must also exclude
\emph{every} lighter logical operator, even one that spreads its support
over many different generator labels. We address this second question
for a particular degree-14 complex. It has only 2,448 group elements,
but each element carries a grid of $14^2$ physical qubits.

\begin{mainthm}
The binary CSS code specified in Section~\ref{sec:instance} has parameters
\[
  [[479{,}808,\ 58{,}838,\ 48]],\qquad
  d_Z=48,\qquad 48\le d_X\le408 .
\]
\end{mainthm}

Here $d_Z$ and $d_X$ are the minimum weights of nontrivial logical
operators of the indicated pure types. The exhibit in
Section~\ref{sec:witness} attains the smaller distance. The exact
value of $d_X$ remains open. The theorem guarantees ideal correction
of arbitrary errors on up to 23 qubits. It gives no running-time
bound for finding a correction.

The weight-48
operator occupies a single generator slice. In that slice, the color
constraints imply that a nonempty support with vanishing color sums
has at least 48 edges. The difficulty is that sums in different slices
can cancel. We use relations among the generator columns to force
several disjoint collections of slices to carry weight simultaneously.
This turns the one-slice obstruction into a test on the full code.

Compared with the equal-rank $[[479{,}808,156{,}738,18]]$ code
on the same complex (Appendix~\ref{app:rate}), our choice of local
ranks $(\dim U,\dim W)=(4,5)$ in place of $(3,3)$ raises the
product-expansion constant $\kappa$ from $1/14$ to $1/13$ and
the distance from $18$ to $48$, at the cost of $97{,}900$ logical qubits.

\clearpage
\pdfbookmark[1]{Proof outline and related work}{outline}
\section*{Proof outline and related work}
\paragraph{From a logical operator to two vertex sets.}
For a fixed label, the qubits form the edges of a bipartite graph.
At an endpoint, add the binary colors of its incident occupied
edges. Across the fourteen labels the resulting sums are evaluations
of a single linear map. We call a vertex exceptional when this map is
nonzero. At an ordinary vertex, any occupied label needs at least
three incident edges. Many ordinary contacts therefore consume the
weight budget quickly. Too few contacts force exceptional vertices
to share neighbors in highly restricted ways.

\paragraph{How the lower bound is assembled.}
Suppose a minimum-weight nontrivial logical operator has weight
at most 47. One of its pure components is a nontrivial logical of
no larger weight. We may thus take a pure word whose weight cannot
be decreased by adding a stabilizer of the same type. The following
steps apply to either component, with the two local codes interchanged.

\begin{tbl}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{.235\linewidth}p{.69\linewidth}@{}}
\toprule
\textbf{Location} & \textbf{Role in the argument}\\\midrule
Sections~\ref{sec:instance}--\ref{sec:notation} &
Construct the code, compute both ranks, exhibit a logical pair and define the two orientations.\\[3pt]
Appendices~\ref{app:geom}--\ref{app:linked} &
Prove the slice, projection and local rank bounds. Each exceptional side must have at least three vertices.\\[3pt]
Sections~\ref{sec:count}--\ref{sec:equality} &
Bound the number of occupied ordinary labels, exclude triples and rule out equality in the label bound.\\[3pt]
Sections~\ref{sec:outliers}--\ref{sec:ending} &
Use neighborhood intersections and permissible stabilizer changes to eliminate all remaining shapes.\\
\bottomrule
\end{tabular*}
\end{tbl}

Section~\ref{sec:search} reports a separate restricted search.
It is independent of the exhaustive lower bound. Section~\ref{sec:replay}
identifies the computational tests used in the proof.
Appendices~\ref{app:product} and~\ref{app:rate} establish the sharp
local product-expansion constant and a designed-rate bound for
the chosen local dimensions. The distance proof uses the geometry
of the support directly.

\paragraph{Relation to earlier work.}
The CSS framework~\cite{CS,Steane} separates the two pure types.
We use the quantum Tanner construction of Leverrier and
Z\'emor~\cite{LZ,LZdec} with four tagged vertex sets.
The degree-14 generators come from the Lubotzky--Phillips--Sarnak
construction~\cite{LPS} at $(p,q)=(13,17)$. Section~\ref{sec:instance}
checks $\Lambda<2\sqrt{13}$ directly.
Radebold, Bartlett and Doherty~\cite{RBD} study explicit instances
and decoder performance. Leverrier, Rozendaal and
Z\'emor~\cite{LRZ} analyze the lifting description and give
small examples with exact distances or upper bounds.
Mian et al.~\cite{Mian} report distance upper bounds from
randomized searches at moderate blocklengths.

For exact distances, Chen, Jafari and Lai~\cite{CJL} study solver-based
certification with DistQLDPC, and Lee's QEDist~\cite{Lee} uses pruned
tree search to certify examples with several thousand qubits.
At $n=479{,}808$ we exploit the two Cayley actions to project supports
onto one graph before enumerating the remaining configurations.

\paragraph{Notation.}
All supports are sets of distinct qubits. Addition of supports is
symmetric difference. A pure word has a single Pauli type, and its
weight is the number of occupied qubits. A check acts on the support
of a binary row. For opposite types, commutation means that the two
supports have even intersection. A logical operator is nontrivial
when it commutes with the checks but lies outside the stabilizer
group, with scalar phases ignored. Throughout the proof we distinguish
the dimension of the code from counts of vertices and labels, for
which the letters $k$ and $n$ are reused locally.

\clearpage
\section{The fixed instance}\label{sec:instance}
\subsection{Local codes and group elements}
All matrices of checks and all codewords are binary. We use $\oplus$ for
addition of binary vectors, including addition of supports by symmetric
difference. The symbols $U$ and $W$ denote row spaces. Their generator
columns are denoted by $u_i$ and $w_i$.
Use the following columns for the two low-dimensional row spaces $U,W$. Integers denote binary vectors with the low bit first. The order of the quaternion generators below is part of the construction.
\[
\begin{array}{c|rrrrrrrrrrrrrr}
\text{label}&0&1&2&3&4&5&6&7&8&9&10&11&12&13\\ \hline
u_i&1&2&4&7&8&11&14&13&6&10&3&12&9&5\\
w_i&1&18&17&2&25&21&22&23&19&26&27&28&29&30
\end{array}
\]
Take $C_A=U$ and $C_B=W^\perp$. Thus the two classical components have parameters $[14,4,7]$ and $[14,9,3]$, with duals $[14,10,3]$ and $[14,5,6]$. Each distance of three follows from distinct nonzero columns and a dependent triple. The two low-dimensional codes are checked by enumerating 15 and 31 nonzero linear functionals.

Let $G=\mathrm{PSL}_2(\mathbb F_{17})$, $M=|G|=2448$. Enumerate all integer tuples $(a,b,c,d)$ of squared norm 13 in increasing lexicographic order with $a>0$ odd and $b,c,d$ even. Use the ordered list $S$ of projective matrices
\[
 8^{-1}\begin{pmatrix}a+4b&c+4d\\-c+4d&a-4b\end{pmatrix}\pmod{17}.
\]
Here $4^2=-1$ and $8^2=13$ in the field. Choose the smaller residue tuple modulo sign. Enumerate $G$ from index zero at the identity by breadth-first right multiplication in generator order. This verifies full size, 14 distinct nonidentity generators, inverse closure and an edge within a distance sphere. Both graphs are simple, connected and nonbipartite, with inversion interchanging left and right.

\paragraph{Exact spectrum.} Refine the identity singleton and its complement by multisets of neighbor colors to a stable 113-cell partition. The integer quotient acts exactly on cell-constant functions. The verifier's monic polynomial of degree 53 kills the identity vector by Horner evaluation. Translation therefore shows it kills the full adjacency matrix. Its scalar resolvent numerator, given by the identity coordinates before successive Horner steps, is coprime to it modulo $2^{31}-1$. A common monic rational factor would be integral and survive reduction, so the polynomial is minimal. After division by $z-14$ the 52 disjoint dyadic sign changes exhaust the roots. Squared endpoint tests give
\[
 7795724296059 < 2^{40}\Lambda <7795724296061 < 2^{40}\cdot2\sqrt{13}.
\]

\subsection{Four tagged parts}
Write $a,b$ now for elements of $S$ or their labels. One qubit $(g,a,b)$ has corners $(g,00)$, $(ag,10)$, $(gb,01)$ and $(agb,11)$ and retains its label pair throughout. Each of the $4M$ grids is filled once per slot. Place $U\otimes W^\perp$ checks at $00,11$ and $U^\perp\otimes W$ checks at $01,10$. Shared lines pair orthogonal factors. The binary matrix product is also checked in full by symmetric differences of the incident row lists.

For $X$-row dependencies, fix $b$ and identify the $11$ endpoint $agb$ with $ag$. The two descriptions of a common column give equations $u_a^\top f_g=u_a^\top f'_{ag}$ in $8M$ bits. For $Z$, fix $a$ and identify $ag$ with $g$. The corresponding equations are $w_b^\top h_g=w_b^\top h'_{gb}$ in $10M$ bits. Exact binary ranks are 19,580 and 24,475. The nullities are 4 and 5, exhausted by constant assignments. Thus the two parts intersect precisely in repeated local tensors. Within one part the grids are disjoint. It follows that
\[
 \rank H_X=(2M-1)36=176220,\quad \rank H_Z=(2M-1)50=244750.
\]
Subtracting both ranks from $196M$ gives $k=58838$. The verifier uses different sparse bases for the two parts of each type without changing the local spaces.

\begin{tbl}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrll@{}}\toprule
Matrix & Rows & Ones & Row weight (count) & Column weights\\\midrule
$H_X$&176,256&4,112,640&21 (117,504), 28 (58,752)&4, 8, 12\\
$H_Z$&244,800&4,406,400&18 (244,800)&2--13, 15\\\bottomrule
\end{tabular*}
\end{tbl}

The largest check has weight 28. For the comparison of local dimensions
and product expansion, see Appendices~\ref{app:product} and~\ref{app:rate}.

\section{An explicit weight-48 logical}\label{sec:witness}
A pure $Z$ operator commuting with the checks is in the kernel of $H_X$, and a pure $X$ operator commuting with the checks is in the kernel of $H_Z$. An odd intersection of two such supports proves both are nontrivial, since every stabilizer has even overlap with the opposite kernel. For CSS codes a nontrivial mixed logical has a nontrivial pure component of no larger weight. We give the complete support construction below.

\subsection{Four orbits of three edges}
Use breadth-first indices for group elements and zero-based indices for generator labels. Write $s_i$ for generator $i$. Let $H$ be the order-four subgroup with indices $\{0,18,1854,73\}$. In the right bipartite cover, use the edges from $hr$ to $hr s_i$ for all $h\in H$ and the following choices.
\begin{tbl}
\begin{tabular*}{.89\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}\toprule
Representative $r$&9&220&1047&51\\
Three labels $i$&$(1,4,9)$&$(2,7,12)$&$(8,0,3)$&$(13,5,6)$\\\bottomrule
\end{tabular*}
\end{tbl}
Convert to the left cover by inversion and exchange of the two parts. Each edge now starts at $g=(hr s_i)^{-1}$ and ends at $s_i g=(hr)^{-1}$. Put the $Z$ support on $(g,i,0)$, where the last entry fixes the first right generator. The 48 edges meet 16 vertices on each side in triples. Their $u_i$ XOR is zero at each endpoint. Since the last label is fixed, the relabeling at the opposite corner is bijective. This proves zero $X$ syndrome.

\subsection{An opposite operator}
From group index 183 close under the two right multiplications $s_0s_1^{-1},s_0s_8^{-1}$. There are 136 group elements. For each such $g$ take the three $X$ qubits $(g,0,j)$, $j\in\{0,1,8\}$. The three right translates coincide as sets by closure and have color XOR $1\oplus18\oplus19=0$. Hence the 408 squares have zero $Z$ syndrome. The two supports meet only at index 35,868, with indexing $196\,\mathrm{index}(g)+14i+j$. The verifier checks these contractions and both full syndromes independently. Therefore $d\le48$.

\section{Contractions and exceptional vertices}\label{sec:notation}
For the lower bound we argue by contradiction. Fix a pure nontrivial
logical of minimum weight and suppose its weight is at most 47.
A \emph{kernel word} of one type is a binary support annihilated by
the checks of the opposite type. Some of the exclusions below hold
for every such word in the weight range. In those cases we show that
the word is a stabilizer.

\paragraph{Two orientations.}
Write $U,W$ for the two lists of nonzero projective binary columns
and also for their row codes. For an $X$ word take $x=ag$, $y=gb$,
primary label $i=a$, transverse label $j=b$, $C=U$, $H=W$.
For a $Z$ word take $x=g$, $y=agb$, $i=b$, $j=a$, $C=W$, $H=U$.
Thus $y=B_j A_i x=A_i B_j x$, where the primary and transverse
actions are respectively left multiplication by $a^{-1}$ and right
multiplication by $b$ in the first case, right multiplication by $b$
and left multiplication by $a$ in the second.
Interchanging the two sides inverts both actions and leaves the
labels and the arguments unchanged.

At each vertex $x$ or $y$, XOR the transverse columns $h_j$ of the
word in each primary slice $i$. The opposite CSS checks say that
each coordinate of this list belongs to $C$. Hence the list equals
$(F c_i)_i$ for a binary linear map $F$, where $c_i$ are the primary
columns. A vertex is exceptional if $F\ne0$. At any other vertex
each occupied slice uses at least three qubits, since the $h_j$ are
distinct and nonzero. Throughout, a singleton means a vertex with
exactly one incident qubit in the specified slice.

Write $X,Y$ for the exceptional sets, $m,n$ for their sizes and $N_A(x)=\{A_i x\}_i$, $N_B(x)=\{B_j x\}_j$. Two vertices on the same side are \emph{linked} if they share a transverse neighbor. A transverse star consists of vertices $x_b$ with $B_{j_b}x_b=z$ for one $z$. A zero-XOR star also satisfies $\sum_b h_{j_b}=0$. An ordinary occurrence is a pair of an ordinary vertex and one of its occupied primary labels.

\paragraph{Finite lemmas used in the reduction.}
We collect the facts needed below so that the logical dependencies are explicit.

\begin{itemize}\setlength{\itemsep}{1pt}
\item Appendices~\ref{app:geom} and~\ref{app:rank}. Two distinct vertices share at most one neighbor in either generator graph. Among $B_j A_i x$ at fixed $x$ the multiplicities are at most two with at most one triple, or one heavy diagonal of multiplicity 14 with all others at most one. There are 24 heavy vertices. On the heavy diagonal the line constraints $F_x c_i\in\langle h_{j(i)}\rangle$, $B_{j(i)}A_i x=x$, have rank 20 even after any four deletions. We recheck this rank, using five deletions for $U$.
\item Appendices~\ref{app:slice}, \ref{app:projection} and~\ref{app:linked}. A nonempty colored transverse edge set with zero incident color XOR on both sides weighs at least 48. Through weight 47 a kernel word is a stabilizer if either exceptional side has size at most two, or consists of a zero-XOR triple, or for $C=W$ consists of three vertices with at least two linked pairs.
\end{itemize}
The 24 vertex permutations used below preserve every $B$ label and permute the $A$ labels. They are reconstructed by propagating each possible heavy image of the identity along $B$ edges. We verify their actions and use 102 orbits. Whenever we move a configuration, we retain all induced orders of the primary columns where needed.

\paragraph{Alignment and clearing.} For each label $i$ identify $x$ with $A_i x$ and sum selected slices by symmetric difference. A relation selects indices whose $c_i$ sum to zero. 
After a tensor toggle that clears all $x$ contractions, suppose the aligned sums of slices vanish for relations spanning $C^\perp$. On each transverse edge the list of bits then belongs to $C$. At each aligned source the matrix also has transverse rows in $H^\perp$. Thus it belongs to $C\otimes H^\perp$, a same-type stabilizer at that grid. This proves the original word was a stabilizer.

\section{A targeted search in both orientations}\label{sec:search}
This preliminary search tests entire local subspaces. Its restrictions play no role in the subsequent global exclusions. Fix either operator type and either direction, writing $y=A_i B_j x$ as in Section~\ref{sec:notation}. In a domain $E$ we allow all 196 qubits at each $x\in E$ and leave $y$ unrestricted.

\paragraph{Exact kernel computation.}
With $P$ a parity-check matrix of $C$ and columns $p_i$, a qubit contributes $p_i\otimes h_j$ to each endpoint syndrome. Group the available columns by $y$ and find a basis of local dependencies by binary elimination. These bases together span the kernel at the $y$ side, as those supports are disjoint. Apply the $x$ syndromes to these basis vectors and take the nullity $D$ of the resulting columns. A group with fewer than $d(C)$ available qubits and no primary label occurring at least three times can be skipped. Its contraction must vanish by the primary distance, and projectivity then forces every entry to vanish.

There are two families of supported stabilizers. A grid centered at $u=A_i x$ carries the tensor $C\otimes H^\perp$ shortened to $i$ with $A_i^{-1}u\in E$. A grid centered at $z=B_jx$ uses the same tensor shortened to $j$ with $B_j^{-1}z\in E$. Write $a,b$ for the respective dimension sums, computed by taking the nullity of the allowed columns of $P$ or the list $H$, times the dimension of the unrestricted factor. The two families are independent for a proper domain. Their full-space intersection consists only of tensors repeated at every center by Section~\ref{sec:instance}, and the entire grid at any omitted $x$ vanishes. Thus $D=a+b$ certifies stabilizer membership for the entire kernel on $E$.

\paragraph{Search families.}
The routine \texttt{verify\_targeted} takes every cyclic subgroup of order $3,4,8,9,17$ and all left and right cosets of the lexicographically first sorted subgroup for each order, using breadth-first indices. Removing duplicates gives respectively $1761,1372,762,677,297$ domains. It also tests $E=N_A(g)\cup N_B(g)$ for each $g$, writing $N_A(g)=\{A_i g\}_i$ and similarly for $B$. Inverses belong to the same generating sets. All $4(4869+2448)$ tests give $D=a+b$.

\paragraph{Perturbations of the weight-48 witness.}
For each direction of the $Z$ type, let $S,T$ be the sets of $x$ and $z=B_j x$ in that witness. Its 48 edges $x\to z$ have zero color XOR in triples at all 16 vertices on each side. Repeat this pattern on any selection of primary labels with indicator $\beta\in\mathbb F_2^{14}$. These are kernel words since at fixed $i$ the relabeling $z\mapsto A_i z$ is bijective. For $\beta\in C$ each word is a sum of stabilizers at $T$.

Test $E=S\cup N_A(g)$ and $S\cup N_B(g)$ for all $g$. All $9792$ tests give $D=a+b+9$. In the first family only the grid at $u=g$ contributes to $a$, with dimension 50. In the second $a=0$ unless $N_A(g)=N_B(g)$, when the domains coincide. We show that for $\beta\notin C$ no sum with the supported stabilizers can have weight below 48. This proves independence modulo these stabilizers of $14-5=9$ dimensions, which by the computed nullities exhaust the remaining kernel.

First add arbitrary $B$-centered stabilizers. At each $z\in T$ any one of the three original columns, indexed by a transverse label, is still nonzero since its primary string is $\beta$ plus a word of $C$. Each occupied primary label has at least three entries because its row belongs to $H^\perp$. Thus at least 48 entries remain on the grids of $T$. For a nonzero additional tensor at $u=g$ the minimum weight is $6\cdot3=18$. Each nonzero tensor outside $T$ at a $B$ center intersecting this tensor in at most three slots can only increase total weight, since it too weighs at least 18 and the $B$ grids are disjoint.

The verifier counts grid intersections directly. In the absence of a heavy pair at $g$ all outside intersections have at most three slots. The $A$ grid meets $T$ in at most ten slots, and ten use at least four different transverse labels. A tensor of weight below 20 uses at most three such labels, since each nonzero column has weight at least six. Hence the loss from cancellation is at most the weight added. In the heavy case $g\notin T$, the $A$ grid meets $T$ in at most four slots, and only the $B$ grid at $g$ can share more than three slots with it. The sum of two nonzero tensors at this pair has weight at least $36-2\cdot14=8$, enough for the four possible cancellations. This proves the claim. In total the preliminary search performed $39{,}060$ domain tests and yielded no shorter logical.

\section{Counting the possible shapes through weight 47}\label{sec:count}

Write $d_0=d(C)$ and $d_2$ for the least weight of the union of
two independent words of the primary code. Thus
$(d_0,d_2)=(6,9)$ for $W$ and $(7,11)$ for $U$. Denote the
exceptional counts by $m,n$ and the numbers of occupied
ordinary vertex--label pairs by $k,l$, respectively. Let $J,K$ be
the numbers of labels appearing among those ordinary pairs.

\paragraph{The ordinary-label inequality.}
For a nontrivial logical of weight at most 47,
\[
       n+K\ge d_0,\qquad m+J\ge d_0.
\]
Indeed $m,n\ge3$ by Appendix~\ref{app:projection}. If $n+K<d_0$,
the repeated endpoints at an exceptional source determine almost all
its active labels. The rank tests in Appendix~\ref{app:rank} exclude
rank at least two. At rank one, the two possible configurations
permit at most two sources in total, contradicting $m\ge3$.
Exchanging sides gives the second inequality.

\paragraph{Integer enumeration.}
Interchange sides so $3\le m\le n$. At weight at most $L$,
\[
 d_0-m\le J\le k\le\lfloor(L-md_0)/3\rfloor,\qquad
 d_0-n\le K\le l\le\lfloor(L-nd_0)/3\rfloor .
\]
A positive pair count requires a positive label count.
If $j$ of the $m$ exceptional vertices have rank at least two, the
number of active vertex--label pairs there is at least
$a=md_0+(d_2-d_0)j$ by the rank profiles. At every rank-one vertex the nonzero values are a single color multiplied by a nonzero word of $C$. For the remaining vertices
enumerate the excess degrees $e_x=\deg(x)-d_0$ as an unordered
list of nonnegative integers of sum at most $L-3k-a$.
At each rank-one $x$ select $s_x=\max(0,d_0-e_x)$ singleton edges,
meaning edges alone at $x$ in their primary label. These exist
since every nonsingleton active label costs an extra edge.
When $s_x>0$ their common color fixes a transverse label $j_x$,
so these distinct neighbors belong to $N_A(B_{j_x}x)$.

Group the positive counts by center $z=B_{j_x}x$. Enumerate all
partitions, disallowing groups of size three if $C=W$ and $m=3$.
In each group $g$ let $o_g$ count ordinary $y$ occurrences reached
by selected edges. We have $o_g\le K$ and $\sum o_g\le l$, since
$(y,i)$ determines $z=A_i^{-1}y$. At most
$\min(3o_g,\sum_{x\in g}\min(s_x,o_g))$ selected edges can be
accounted for by the three base incidences per ordinary occurrence.
Subtract this number from $\sum_{x\in g}s_x$ to get $b_g$.

Each exceptional $y$ reached from $g$ receives those edges at the
same primary label, contributing at most one base incidence. Let
$p_g$ count these distinct $y$, truncated at $b_g$. Then
\[
 \max(0,\max_{x\in g}s_x-o_g)\le p_g\le\min(n,b_g),\qquad
 \sum_g\binom{p_g}{2}\le\binom n2,\qquad p_g+p_{g'}\le n+1
 \quad(g\ne g').
\]
Indeed distinct centers share at most one neighbor, and truncation
preserves the lower bound by the definition of $b_g$. Thus
$\sum_g(b_g-p_g)$ is a lower bound on the excess over ordinary and
exceptional base incidences at the opposite side. Minimize this
over all choices to get $u$ for each $a$. Reverse the roles to get
$(b,v)$. Require $a+v+3k\le L$ and $b+u+3l\le L$.

It suffices to consider $e_x\le d_0$, using total
$\min\{L-3k-a,(m-j)d_0\}$. Indeed any larger entry can be
truncated and any spare units distributed up to the cap.
This only decreases the number of selected singleton edges,
which are an arbitrary subset for the argument.

The verifier records $[d_0,m,n,k,l,J,K,L_{\min}]$,
where the last entry is the first successful budget among 37 through 47.
The tests are monotone in the budget. The column at 47 covers every lighter weight as well. The intermediate columns record how the set of candidates grows.
The counts below precede the subsequent geometric exclusions.
\begin{center}\small\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{cc|rrrrrrrrrrr}
$C$&$(m,n)$&37&38&39&40&41&42&43&44&45&46&47\\\hline
$W$&$(3,3)$&36&45&100&109&156&225&298&358&536&603&687\\
$W$&$(3,4)$&15&27&65&75&98&183&209&258&393&462&514\\
$W$&$(3,5)$&0&2&9&15&26&60&81&118&215&247&319\\
$W$&$(3,6)$&0&0&0&0&0&5&9&19&44&66&76\\
$W$&$(4,4)$&1&6&13&24&32&74&128&143&250&329&368\\
$W$&$(4,5)$&0&0&0&1&2&10&25&37&77&112&162\\
$W$&$(4,6)$&0&0&0&0&0&0&1&2&6&15&23\\
$W$&$(5,5)$&0&0&0&0&0&0&1&4&11&24&47\\
$W$&$(5,6)$&0&0&0&0&0&0&0&0&0&1&3\\
$U$&$(3,3)$&1&6&20&20&31&76&76&93&193&199&216\\
$U$&$(3,4)$&0&0&0&0&1&5&11&22&48&78&100\\
$U$&$(3,5)$&0&0&0&0&0&0&0&0&0&2&7\\
$U$&$(4,4)$&0&0&0&0&0&0&0&1&1&6&14\\
\hline\multicolumn{2}{c|}{All}&53&86&207&244&346&638&839&1055&1774&2144&2536\\
\end{tabular}
\end{center}

\section{Excluding every three-vertex exceptional side}
\label{sec:triples}
Suppose the weight is at most 47 and $X=\{x,a,b\}$ is exactly one exceptional side. No assumption is needed about the other side. We show that the word is a stabilizer. We may omit zero-XOR transverse stars for either primary code and triples with at least two linked pairs for $C=W$, by Appendices~\ref{app:projection} and~\ref{app:linked}. We include the linked triples for $C=U$.

\paragraph{Projection budget.}
Write $S=\bigcup_{v\in X}N_A(v)$, $N_A(v)=\{A_i v\}_i$.
For a relation $T$ of size three through five, meaning $\sum_{i\in T}c_i=0$, align each slice by $z=A_i v$ and add its edges modulo two to obtain $f_T$. The edges are $z\to y=B_jz$, colored $h_j$. All $y$ and all $z\notin S$ have zero incident color XOR. At a unique occurrence $z=A_i v$ in $S$ the XOR equals $F_vc_i$ if $i\in T$. Call $f_T$ light when $|f_T|\le15$. Three disjoint relations cannot all fail to be light, since $3\cdot16>47$ and disjoint projections count each original edge at most once. Every three prescribed distinct labels extend to three disjoint relations, one through each label, by enumeration of 217 relations for $U$ and 114 for $W$. Thus at most two labels in total can force every relation containing them to fail lightness.

The projection budget and the bound of two violating labels apply to any number of exceptions. By projectivity, a light projection uses at most five $y$ vertices. Each occupied exterior vertex $z\notin S$ needs at least three such neighbors. Since no two vertices share two neighbors, three exterior vertices would require at least six. If two occur, their neighborhoods are triples meeting in one $y_*$ and all five $y$ vertices have degree three.

\paragraph{Generating the triples.}
The 24 symmetries of Appendix~\ref{app:projection} commute with $B_j$ and permute the $A_i$. They have 102 vertex orbits. Our enumeration in \texttt{verify\_triples} normalizes a vertex in each of the following three cases. The preliminary tests use only unordered primary neighborhoods. Every induced primary permutation is tested where the column order matters. Define
\[
 M_y(v)=\{j:B_j^{-1}y\in N_A(v)\},\qquad
 M_y(X)=\bigcup_{v\in X}M_y(v).
\]
First suppose all light projections have no exterior vertex. For a given $v\in X$ mark $i$ if $z=A_i v$ is shared with another primary neighborhood, or some edge $(z,B_j z)$ belongs to an internal zero-XOR subset at $y=B_j z$. The second condition is exactly $h_j\in\langle h_r:r\in M_y(X)\setminus\{j\}\rangle$. Unmarked active labels force all their relations to fail lightness. Hence at least $d_0-2$ marks are needed at each $v$, where $d_0=d(C)$. Root at an exceptional vertex minimizing, in order, its mark count with itself alone and its orbit minimum. For each root and partner, bit sets record all third vertices with sufficient marks. A lookup at each of the other two roots tests the same condition there.

Next suppose a light projection has just one exterior vertex $z$. Normalize $z$ and choose its labels, a zero-XOR set of size three through five. For each label $j$ at $z$ we require
\[
 h_j\in\langle h_r:r\in M_{B_j z}(X)\rangle . \tag{*}
\]
Call a vertex a contributor to this requirement if its own label set at $B_jz$ is nonempty. A table indexed by partial label set gives all vertices completing (*) when added. Choose any three requirements, testing all others before emitting a candidate. If one chosen requirement can be met by a single member of $X$, fix that member and solve the other two as below. Otherwise each chosen requirement has at least two contributors. At least two members of $X$ must each contribute to at least two chosen requirements, and between them they touch all three. Enumerate that pair and intersect the completion tables for the third member.

Finally suppose there are two exterior vertices. Normalize $y_*$ and choose its one internal label and two exterior labels with zero XOR. The internal neighbor fixes one member of $X$ up to its fourteen primary preimages. Each exterior vertex has two further labels completing a zero-XOR triple. With one member fixed, solve (*) for the two remaining neighbors of the first exterior vertex, then test both requirements at the second. Both exterior vertices are kept outside $S$.

For the two-requirement subroutine, discard requirements met by the fixed vertex alone. With one remaining, choose a contributor and look up all completions. With two remaining, either a second member contributes to both, or each of the two additional members can separately complete one requirement. These alternatives exhaust the possibilities. All choices are unrestricted if no requirement remains.

\paragraph{Checking the candidates.}
For each resulting $X$, form the set $D$ of potential $y$ vertices by including internal zero-XOR subsets, the neighbors of any single exterior zero-XOR star satisfying (*), and all five neighbors in any two-exterior configuration as above. At the single-exterior step we initially take all eligible neighbors if any zero-XOR subset exists. At a shared $z$ allow the full color space. At an unshared $z$ first allow all edges to $D$. Require at least $d_0-2$ such available or shared positions per vertex. Then restrict internal edges to those participating in an internal zero-XOR subset, or incident to $y$ used in one of the possible exterior configurations, now enforcing the star size bound. Let $V_i(v)$ be the span of allowed colors at $A_i v$.

At most two primary labels across the vertices can violate $F_v c_i\in V_i(v)$. Start with all nonzero colors possible for $F_v$. Given a current list $P$, count the spaces meeting $P$. If there are fewer than $d_2-2$, where $d_2$ equals 11 for $U$ and 9 for $W$, rank at least two is impossible by the minimum support of a two-dimensional subcode. Retain only colors lying in at least $d_0-2$ spaces and stop. Otherwise, if a linear functional is nonzero on $P\cap V_i(v)$ at no more than $d_0-3$ positions, its composition with $F_v$ vanishes by minimum distance. Intersect $P$ with its kernel and iterate to stability. Empty lists exclude the triple.

\begin{center}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Primary & Internal & One & Two & Available & Heavy & Fixed & Orders\\
\midrule
$U$ & 1,148 & 604 & 0 & 327 & 253 & 0 & 0\\
$U$ reversed & 1,141 & 636 & 0 & 319 & 253 & 0 & 0\\
$W$ & 31,350 & 98,266 & 284 & 23,232 & 208 & 57 & 88\\
$W$ reversed & 31,369 & 98,268 & 284 & 23,247 & 208 & 57 & 90\\
\bottomrule
\end{tabular}
\end{center}
The first three counts include repeated candidates. After removing repeated sets, stars and previously treated linked triples, \emph{Available} counts sets passing the initial position test. Only the heavy and fixed cases survive the color restrictions.

In every heavy case some $v$ has $N_A(v)=N_B(v)$, with at most two positions shared or reaching any member of $D$ other than $v$. Deleting those positions and the two allowed violations forces $F_v=0$ by the heavy rank test of Appendix~\ref{app:rank}. Each fixed case has at least one vertex with only one possible nonzero color $h$, hence contractions $h\alpha_i$ for some nonzero $\alpha\in C$. Test every primary permutation $\pi$ and every such word, requiring the union of failures over fixed vertices to have size at most two. \emph{Orders} counts surviving pairs of a triple and a permutation.

For every surviving pair, repeat the projection test for each relation using $S_T=\{A_{\pi(i)}v:v\in X,\ i\in T\}$ in place of $S$, restricting to $y\in D$. Include internal zero-XOR possibilities and both exterior tests, allowing a single exterior vertex as soon as it has three eligible neighbors. If $v$ has fixed color $h$, $i\in T$, $\alpha_i=1$ and $A_{\pi(i)}v$ is unshared in this listing, the span of its colors reaching retained $y$ must contain $h$. Otherwise $T$ cannot be light. In every surviving pair some fixed vertex has three disjoint failing relations for \emph{each} word with at most two violations. This contradicts the projection budget and proves the claim.

\section{A whole neighborhood at once}
\label{sec:spheres}
For a nontrivial logical of weight at most 47, neither exceptional side lies in a single primary or transverse neighborhood. We prove this for $X$ by testing the full neighborhood $P$, allowing zero maps on $P\setminus X$. We keep the projection notation from Section~\ref{sec:triples}.

\paragraph{What a light relation forces.}
Normalize the center $c$ using the same 24 symmetries. For each induced primary permutation $\pi$, regard the columns, words and relations of $C$ as relabeled by $\pi$. Write $S=\bigcup_{v\in P}N_A(v)$ and $S_T=\{A_i v:v\in P,\,i\in T\}$. Compute $D$ for $S$ and then $D_T\subseteq D$ for $S_T$ by the internal, single-exterior and two-exterior tests of Section~\ref{sec:triples}. In the single-exterior test require a nonempty zero-XOR subset at the exterior vertex. Every light projection is supported at $y$ vertices in $D_T$. Its contraction at $z$ is
\[
 \sum_{\substack{v\in P,\ i\in T\\A_i v=z}} F_v c_i .
\]
Suppose a scalar primary word must vanish on a specified set $I_T\subseteq T$ whenever $f_T$ is light. If every nonzero word meets $I_T$ for three disjoint relations $T$, the word must vanish identically. We call this the packing test. Relations of lengths three and four are tried first and those of length five added where necessary.

\paragraph{Primary neighborhood.}
Take $P=\{A_i^{-1}c\}_i$. Each $z=A_i v\ne c$ occurs just once by absence of four-cycles. For $v\in P$ use the indices $i\in T$ with $A_i v\ne c$ and $N_B(A_i v)\cap D_T=\varnothing$. A light projection forces $F_v c_i=0$ there. The packing test applies to every scalar component of $F_v$. Excluding the one orbit of centers with $N_A(c)=N_B(c)$, the counts among $101\cdot24$ center/order pairs per orientation are
\[
\begin{array}{c|rrrr}
\text{Number of vertices left possible}&0&1&2&3\\\hline
U&2400&0&0&24\\
W&2160&192&72&0
\end{array}
\]
Thus $|X|\le3$, already excluded.

\paragraph{Transverse neighborhood.}
Now take $P=\{v_j=B_j^{-1}c\}_j$, put $y_i=A_i c$ and write $z_{ij}=A_i v_j$. Then $B_j z_{ij}=y_i$. Our goal is
\[
  F_{v_j}c_i=h_j\alpha_{ji},\qquad
  \sum_j F_{v_j}=0,\qquad \alpha_{j,*}\in C . \tag{S}
\]
For a fixed $j$ take $I_T$ where $z_{ij}$ is unshared in $S_T$ and its neighbors in $D_T$ lie in $\{y_i\}$. Indeed $y_i$ is its only neighbor among $\{y_s:s\in T\}$ when unshared. A light projection there has contraction in the line $\langle h_j\rangle$. Apply the packing test to the components of $F_{v_j}$ modulo this line.

To strengthen this test as needed, consider a functional $p$ annihilating $h_j$. Allow $z_{ij}$ if all colors on its edges to $D_T$ are killed by $p$, and no other occurrence there comes from a vertex still lacking its line conclusion. Other occurrences already have colors in the corresponding lines, all killed by $p$, since all $y_s$ with $s\in T$ are in $D_T$. Thus $pF_{v_j}c_i=0$ for light projections. The successful functionals must span the annihilator of $h_j$. This proves the line conclusion and hence the primary row condition in (S).

Fix $i\in T$. At $z_{ij}$ the actual projected edges and the proposed edges $(z_{sr},y_s)$ with $\alpha_{rs}=1$, $s\in T$, have identical incident color XOR. Both go to $D_T$. Thus the edge to $y_i$ is forced unless $h_j$ is in the span of the other available colors at $z_{ij}$. Let $L_{i,T}$ be the span of these potentially unforced $h_j$, over $j$. Since the actual XOR at $y_i$ vanishes, $(\sum_j F_{v_j})c_i$ lies in $L_{i,T}$ for a light projection. Apply the packing test using $L_{i,T}=0$. All $101\cdot24$ pairs per orientation and primary code pass both conclusions. Exactly 32 individual line tests for $W$ in each orientation require the strengthening by functionals.

\paragraph{The common neighborhood.}
The remaining orbit has $N_A(c)=N_B(c)$ and representative the identity. Here the only shared $z$ is $c$ itself. Call $i\in T$ clean when every $z_{ij}\ne c$ has no neighbor in $D_T$ outside $\{y_s:0\le s<14\}$. Among the latter it sees only $y_i$. For each five-set of labels the verifier finds three disjoint relations each with a clean member of that five-set, for all $24\binom{14}{5}=48{,}048$ tests per orientation. Thus any property holding at clean indices of light projections fails on at most four indices. Each $F_{v_j}$ lies in its required line except for those indices and the single shared position, hence everywhere by $d_0\ge6$. At a clean index of a light projection, the sum in (S) evaluated on $c_i$ belongs to the line of the unique edge $c\to y_i$, by the zero XOR at $y_i$. For each order, even after deleting four arbitrary labels the remaining line conditions on the sum have binary rank 20. The verifier imposes each condition by expressing all output bits in terms of one pivot bit of the prescribed color. All $24\binom{14}{4}=24{,}024$ systems have full rank. This gives (S).

\paragraph{Clearing without increasing the projected budget.}
Equation (S) makes $(\alpha_{ji})$ a tensor stabilizer at $c$, since its primary rows are in $C$ and each transverse column belongs to $H^\perp$. Toggling it clears all $v$ contractions. To bound the resulting projections simultaneously for different rows, retain relations satisfying
\[
             2|T\cap\operatorname{supp}u|\le\mathrm{wt}(u)
                   \quad\text{for every } u\in C.
\]
Among sizes three through five there are 49 such relations of rank 10 for $U$ and 24 of rank 9 for $W$, spanning the respective duals. For each such $T$, at least $\sum_j|\operatorname{supp}\alpha_{j,*}\setminus T|$ original edges are omitted. Toggling adds at most $\sum_j|\operatorname{supp}\alpha_{j,*}\cap T|$ projected edges, no larger than the omitted count. Thus the cleared projection has weight at most 47 and zero contractions on both sides. The colored-slice bound makes it empty. The spanning property then gives a stabilizer by the zero-exception argument in Appendix~\ref{app:projection}. This proves the assertion. All finite tests are in \texttt{verify\_spheres}.

\section{The equality case of the ordinary-label bound}\label{sec:equality}
We improve the previous inequality to
\[
                  n+K\ge d_0+1,\qquad m+J\ge d_0+1
\]
for a nontrivial logical of weight at most 47. Both directions are checked.
Before excluding triples the count leaves $3\le n\le 6$ for $W$ and $3\le n\le5$
for $U$ after allowing either side to play the role of $Y$.

\paragraph{An individual row.}
Fix a set $I$ of $d_0-n$ primary labels. Consider one exceptional
$x$ all of whose edges outside $I$ end in $Y$. The calculations here
apply also when $I$ is chosen separately for each $x$.
Write $h_j$ for the columns of the transverse list $H$ and $c_i$ for
the columns of $C$. We call $(Y,I)$ canonical if for a minimum word
$\alpha\in C$ and some $z$,
\[
 I\subseteq\operatorname{supp}\alpha,\qquad
 Y=\{A_i z:i\in P\},\qquad P=\operatorname{supp}\alpha\setminus I.
\]
Here $z$ is unique by absence of four-cycles, and $P,\alpha$ follow.
The verification proves the following alternatives.
\begin{enumerate}
\item For a canonical pair, every possible exceptional $x$ has
$B_j x=z$ for some $j$ and $F_xc_i=\alpha_i h_j$ for all $i$.
\item For each noncanonical pair, at most two distinct exceptional
$x$ are possible.
\end{enumerate}
We give full details of the finite test. A record consists of
$x$, its ordered list of values $F_xc_i$, the set $I$, and the
set $Y_0$ of endpoints used outside $I$. A complete record specifies
$Y=Y_0$. A partial one has $|Y_0|=n-1$ and allows one further point anywhere.

\paragraph{Heavy rows.}
If the heavy opponent is used outside $I$, at most $n-1$ other
edges occur there. Write $v_i$ for the transverse column leading
to the heavy opponent at index $i$. Thus all but at most $d_0-1$
labels must satisfy $F_xc_i\in\{0,v_i\}$.
For every choice of $d_0-1$ deletions the verifier solves these
binary linear systems in 20 bits and finds nullity zero or one.
Every nonzero solution violates the membership test on exactly
the deleted labels. Choose $I$ among them and on each remaining
deleted label place a single additional edge with column
$F_xc_i$ or $F_xc_i+v_i$, allowing the heavy edge to be absent
or present. Keep only distinct endpoints, including the heavy
opponent. If it is unused the row has no repeated endpoint,
covered next.

\paragraph{Other rows.}
A row with no repeated endpoint outside $I$ uses at most $n$
edges there. Since a nonzero contraction needs $d_0$ active labels,
there are exactly $n$ such edges in distinct labels, and the active
labels together with $I$ give a set of size $d_0$.
The map must have rank one since $d_2>d_0$.
The common transverse column then gives the canonical case.

For the rest, take the $t\ge1$ endpoints each used at least twice
outside $I$. Select their used edges, at least two each, by the same
bucket enumeration as in Appendix~\ref{app:rank}. There are at most
$2t+1$ edges, and we write $v_i$ for their XOR at label $i$.
The list $(F_xc_i)_i$ differs from $v$ in at most
$b=|I|+n-t=d_0-t$ positions. For rank at least two we require
$2t+1\ge d_2-b$, so $t\ge d_2-d_0-1$. The bit-row test from
Appendix~\ref{app:rank} now uses all words within $b\le4$ flips of
each bit row of $v$. Retain only selections meeting at least
$d_2-b$ labels. Counts in either orientation are
\[
\begin{array}{c|rrrrr}
 C\backslash t&2&3&4&5&6\\\hline
 W&2304&145824&457008&898560&1359744\\
 U&-&2304&105072&259488&-
\end{array}
\]
No choice of rows with two distinct nonzero words has at most
$b$ positions in the union of the error sets.
The enumeration uses the 24 label-preserving transverse symmetries
of Appendix~\ref{app:projection}. From 102 representatives it applies all 24
induced primary permutations before testing the code constraints.

\paragraph{Rank-one completion.}
Write $F_xc_i=\alpha_i h$ with $\alpha$ a nonzero primary word.
Let $c$ count occurrences of $h$ in $v$.
Then $c\ge t$, since at most $d_0-t$ other positions are available.
This leaves at most $t+1$ other distinct nonzero values in $v$.
Direct enumeration gives $c\le t+1$. When $c=t$, every
$v_i\notin\{0,h\}$ must be repaired by a single edge of color
$v_i+h$ since all $n-t$ remaining endpoints are needed to
reach $d_0$ active labels. After this test, $h$ always occurs
as a transverse column, also in the $c=t+1$ case.

Try each $\alpha$ of weight at most $d_0+1$, which suffices since
$\mathrm{wt}(\alpha)\le c+d_0-t$.
Let $D$ be the set of labels of the repeated edges and put
$R=\{i:v_i\ne\alpha_i h\}$. Necessarily
$|R|\le d_0-t$. Also $|R|\ge d_0-c\ge d_0-t-1$.
The omitted labels $I$ avoid $D$. There are only the following choices.
\begin{itemize}
\item Choose all $|I|$ labels in $R\setminus D$ and assign one
edge of the required color $v_i+\alpha_i h$ to every remaining
$i\in R$. If $|R|=d_0-t-1$, either leave one endpoint unspecified
or replace one required edge by any two with the same XOR.
The second choice also covers a required color absent from $H$.
\item If $|R|=d_0-t-1$ and $|I|>0$, one omitted label can instead
be outside $D\cup R$, with the others in $R\setminus D$.
Use single edges for every required repair.
\end{itemize}
These choices exhaust the budget of $n-t$ additional edges, apart
from at most one unused edge. An index needing no repair cannot use
a lone additional edge. Reject repeated new endpoints.

\paragraph{Comparing records.}
A canonical completion is checked directly for the asserted form
of $F_x$. For a partial record at least two points are fixed,
so at most one center and one minimum word can give such a completion. Indeed two competing minimum words would share at least $d_0-1$ indices and differ in at most two.
For each complete noncanonical $(Y,I)$ all records have the same
source $x$. Each partial $(Y_0,I)$ likewise has a unique source.
For a complete noncanonical pair, add all partial records obtained
by dropping one point. At most two distinct sources remain.
For completions using only partial records it suffices to join
two partial sets with common $I$ and $n-2$ common points,
then check all deletions from their union.
Every completion with at least three distinct sources is canonical.
The counts of distinct complete noncanonical pairs and partial pairs
in the two orientations are
\[
\begin{array}{cc|rr|rr}
 C&n&\text{complete}&\text{reversed}&\text{partial}&\text{reversed}\\\hline
 W&3&609814&609850&1764&1764\\
 W&4&1004162&1004182&6956&6956\\
 W&5&773522&773426&7750&7750\\
 W&6&235362&235270&1934&1934\\
 U&3&172736&172668&504&504\\
 U&4&388404&388254&3128&3120\\
 U&5&430280&430180&6970&6946
\end{array}
\]
This proves the alternatives by exhaustive enumeration.

\paragraph{Eliminating a common omitted set.}
If $n+K=d_0$, choose $I$ to be all ordinary labels on the $Y$ side.
There are at least three sources, so $(Y,I)$ is canonical. This puts $Y$ in a primary neighborhood, already excluded by Section~\ref{sec:spheres}. Applying the argument in both directions proves the strict improvement.
\paragraph{A pointwise consequence for $W$.}
For $n=5,6$ suppose $Y$ is not contained in any $N_A(z)$.
Even allowing the omitted labels to vary with $x$, at most
$7-n$ distinct exceptional $x$ can have ordinary contacts
on at most $6-n$ labels. Indeed, enlarge such label sets arbitrarily
to size $6-n$. The no-repetition case would require an $A$-neighborhood.
Dropping $I$ from the remaining records, the verifier finds
678,570 and 678,466 distinct complete sets outside $A$-neighborhoods
for $n=5$ in the two directions, of which 48 and 56 have two sources.
All others have one. For $n=6$ the counts are 218,698 and 218,606,
all with one source. The partial sets have 4,440 distinct bases for
$n=5$ and 1,934 for $n=6$, in each direction. Each base has at most
$7-n$ sources. No complete set outside an $A$-neighborhood contains
a partial base, and the union of any two different partial bases
meeting in $n-2$ points is contained in an $A$-neighborhood.
For every partial base $Y_0$, its $n-1$ points belong to
$N_A(z)=N_B(z)$ for one heavy center $z$, with all the associated
sources also in $N_B(z)$. The verifier checks these last conditions
on the actual vertex indices before applying symmetry reductions.

\section{One vertex outside a common neighborhood}
\label{sec:outliers}
Suppose $C=W$ and the exceptional side $X$ lies in $N_A(c)\cup\{v\}$ with $N_A(c)=N_B(c)$. We prove that a kernel word of weight at most 47 in this case is a stabilizer. The sphere result already treats $X\subseteq N_A(c)$. Thus assume $v\in X\setminus N_A(c)$. The 24 symmetries send the common center to the identity, of index zero. Use $P=N_A(1)=N_B(1)$ and all 24 induced primary orders in these coordinates. The range $v\notin P$ has $2{,}448-14=2{,}434$ vertices, including the identity.

\paragraph{Testing the exceptional map at $v$.}
For every primary relation $T$ of size three through five in the current order, set
\[
     S_T^0=\{A_i u:u\in P,\ i\in T\},\qquad
     S_T=S_T^0\cup\{A_i v:i\in T\}.
\]
For $i\in T$, if $A_i v\notin S_T^0$, its contraction in $f_T$ equals $F_v c_i$. The fourteen primary neighbors of $v$ are distinct, and no other exceptional vertex contributes at that location. Let $D_T$ contain the possible $y$ endpoints of a light $f_T$. Form
\[
 I_T(v)=\{i\in T:A_i v\notin S_T^0,\quad N_B(A_i v)\cap D_T=\varnothing\}.
\]
Lightness then forces $F_v c_i=0$ on $I_T(v)$. For every one of the 31 nonzero primary words, test whether it meets $I_T(v)$ for three pairwise disjoint relations $T$. If so for every word, the packing test of Section~\ref{sec:spheres} forces $F_v=0$.

\paragraph{Computing the endpoint sets.}
The enumeration reuses data for $S_T^0$ over all $v$. At $y$ record the internal labels $M_y=\{j:B_j^{-1}y\in S_T^0\}$, and include $y$ in $D_T$ if its internal colors have a nonempty dependence. At a proposed exterior $z$, record $j$ if $y=B_jz$, $j\notin M_y$ and $h_j$ lies in the span of the internal colors at $y$. Updating from $S_T^0$ to $S_T$ changes internal labels only at neighbors of the added vertices. Recompute these local tests with the enlarged masks, adding every newly admitted endpoint and every newly eligible exterior label. Retaining old entries, including those at a vertex that has become internal, can only enlarge the resulting set.

If a proposed exterior vertex has a dependent set of eligible colors, include all its eligible endpoints. For two exterior vertices, use the test of Section~\ref{sec:triples}. At each choose two eligible labels whose colors determine the third, requiring a common third endpoint and the XOR of the two third colors among its updated internal colors. Include all five endpoints of every match. These tests suffice because at most two exterior vertices occur in a light projection. In the two-vertex case both have degree three and their shared endpoint has exactly one internal edge.

In either orientation 2,432 vertices pass the packing test in every order. The residual indices are $197,1107$ in the first orientation and $380,1212$ in the reverse. For each residual index just eight pairs of an order and a nonzero primary word remain. We next eliminate these vertices using their heavy line conditions.

\paragraph{The four remaining heavy vertices.}
The routine \texttt{verify\_last\_heavy} checks all four indices $v\in\{197,1107,380,1212\}$ in each orientation for $W$, with all 24 primary orders. Allow $X$ to be any subset of $P\cup\{v\}$ containing $v$, where $P=N_A(1)$ and $1$ is the identity of index zero. For each relation $T$ take $S_T$ for this full set. Bound the possible $y$ of a light projection by the internal zero-XOR test and the following relaxed exterior test. For each exterior $z$ collect labels $j$ with $h_j$ spanned by the internal colors at $B_jz$. If at least two labels are collected, include all their endpoints. For each collected pair include also the endpoint of the third color determined by XOR, if present and incident to an internal edge. This covers one exterior vertex and both triples in the two-exterior case, including their shared endpoint.

Mark $i\in T$ when $A_i v$ is unshared and its only possible neighbor in this list is $v$ itself, allowing no neighbors as well. At such an index a light projection forces $F_v c_i$ into the line of the edge $A_i v\to v$. Each five-set of labels meets these marks for three disjoint relations. Thus at most four labels can violate the line conditions. The verifier checks all $192{,}192$ packing tests and $96{,}096$ four-deletion systems per orientation. Each system has rank 20, forcing $F_v=0$ and giving the contradiction.

\section{Four exceptions containing a zero-XOR star}
Suppose $X$ consists of four exceptions, with a subset of $s=3$ or $4$ satisfying $B_{j_b}x_b=c$ and $\bigoplus_{b=1}^s h_{j_b}=0$. There are no restrictions on the other side. We show the word is a stabilizer through weight 47. Write $\tau=(h_{j_1},\ldots,h_{j_s})$ padded by zero in the fourth component for $s=3$. We prove
\[
      (F_{x_b}c_i)_{b=1}^4=\alpha_i\tau,\qquad \alpha\in C.
\]
For $s=3$ this contradicts the fourth exception. For $s=4$ toggle the tensor at $c$ with factors $\alpha$ and the transverse four-set. This clears all four contractions. For any relation $T$ with $2|T\cap\operatorname{supp}\alpha|\le|\operatorname{supp}\alpha|$, the resulting ordinary projection has weight at most
\[
 47-4|\operatorname{supp}\alpha\setminus T|+4|\operatorname{supp}\alpha\cap T|\le47.
\]
Indeed at each active label the original support pays one edge at every exception. Thus these projections vanish. The eligible relations of sizes three through five span $C^\perp$ by binary rank for every $\alpha$, so the toggled support is a stabilizer as in Appendix~\ref{app:projection}.

\paragraph{Finite reduction.}
Use the same projection notation as in Appendices~\ref{app:projection} and~\ref{app:linked}. Put $S=\bigcup_{x\in X}N_A(x)$ and $M_y=\{j:B_j^{-1}y\in S\}$. A projection is light up to 15 edges. Three disjoint nonlight projections would cost at least 48. The same packing of relations gives at most two labels each of which forces every containing relation to be nonlight. The routine \texttt{verify\_star\_four} fixes one of the 102 representatives of $c$ and enumerates all zero-XOR transverse $s$-sets. It tries each of the other 2445 vertices when $s=3$. Every test depending on primary columns takes all 24 induced permutations into account.

For $s=3$ first apply the image tests of Section~\ref{sec:triples} to the fourth vertex $v$, then to all four. The counts needed for rank one and for rank at least two are respectively $d(C)-2$ compatible positions of a common color and $d_2(C)-2$ nonzero spaces. A heavy vertex requires at least three positions shared or reaching a possible $y$ other than its heavy partner, by the four-deletion test of the heavy rank conditions. These necessary conditions do not depend on the number of exceptions.

The first pass treats all choices of $v$ simultaneously with integer bit sets. At each $y$ form $M_y$ by adjoining the contribution of $v$ to the first three. An internal edge at label $j$ can be used without an exterior edge there only if $h_j$ lies in the span of the other colors in $M_y$. Count those positions and shared positions at $v$, ignoring the heavy partner in the heavy test. Also retain every candidate permitting exterior edges by the following tests. An exterior $z$ must have at least three incident colors and zero XOR. For its neighbors with a single exterior edge at color $j$, $h_j$ must belong to the span at $y$. Thus retain the possibility of one exterior whenever these eligible colors have a nonempty dependence. For two exteriors each has two eligible contacts whose color sum fixes its third edge to the common neighbor. The sum of the two third colors must occur internally there. The calculation caches the tests with no contribution from the initial three, updating at the $y$ they reach. Keeping extra candidates from the cache is harmless.

\paragraph{An additional test for the primary code W.}
Put $D(z)=\{i:z=A_i x,\ x\in X\}$. At a given $y$ call an internal neighbor $z'$ freely available if its edge to $y$ occurs in a zero-XOR set at $z'$ using only the possible $y$ vertices. This precaution allows edges at positions where $D(z')\cap T$ is empty but the incident XOR vanishes.

For each $z=A_i v$ begin a set $P_i$ with $D(z)\setminus\{i\}$. Consider all its possible endpoints $y$. Set $P_i=\{i\}$ and stop for this label if any such $y$ may have an exterior edge, or if $zy$ occurs in an internal zero-XOR set at $y$ using only freely available edges and neighbors $z'$ with $i\in D(z')$. Otherwise, whenever $zy$ participates in any internal dependence at $y$, adjoin to $P_i$ all $D(z')$ for the other neighbors that are neither freely available nor supplied by $i$.

If $F_v c_i\ne 0$, a relation containing $i$ and avoiding $P_i$ must be nonlight. Indeed $z$ has its indicated nonzero contraction, but no possible edge from it can be balanced at its endpoint. Try each nonzero binary word in $C$ as a coordinate of the fourth map. Reject whenever three disjoint relations must be nonlight by this rule. For the shortcut when three active $P_i$ are empty, the packing test on prescribed labels applies directly.

\paragraph{Joint linear tests.}
For completeness we describe how the star test of Appendix~\ref{app:projection} extends to the four components. A light projection has a canonical possible star at each $A_i c$ with entries $h_{j_b}$ at $A_i x_b$, $b\le s$. Retain in a set $K$ every $y$ possibly incident to exterior edges, and every $y$ whose internal zero-XOR sets are not generated by the canonical star there (or by the empty set elsewhere). At each label $i$ let $V_i$ contain the line $\langle\tau\rangle$ and, in component $b$, each color leading from $A_i x_b$ to $K$. Allow every color in components shared with another primary neighborhood. A light relation containing $i$ requires $F c_i\in V_i$ for the four-component map $F$, since contributions outside $K$ at unshared positions occur only as canonical stars. Thus at most two labels can fail membership.

Mark the positions with a shared component or an edge into $K$. Outside them the test space is the star line. Omit up to $d(C)-3$ marked positions and span the remaining marked spaces together with the line. This span contains the image of $F$, since any functional vanishing on it gives a word of weight at most $d(C)-1$. Intersect the resulting spans and restrict each test space to the intersection, repeating up to three times. Work modulo the star line in the remaining image space. Try each induced permutation and omit two membership conditions in every way. Binary elimination enumerates all remaining nonzero maps. When $s=3$ one need only consider maps with nonzero fourth component.

For each relation sum the four image entries over its labels at their actual $z$ coordinates. The resulting boundary must, for light projections, lie in the span of canonical stars and the internal boundaries of every zero-XOR set at $y\in K$. At $y$ possibly incident to exterior edges, also allow all internal edges independently. Including canonical stars makes this test independent of the lift. The verifier requires three disjoint failed relations for every remaining map, proving the claimed restriction to the star line.

The finite counts below use the first orientation of each operator type in Section~\ref{sec:notation} and its reverse. A case counts a choice of normalized center, star labels and, if applicable, fourth vertex. The last two columns count cases reaching the binary systems and enumerated maps after quotienting. For $s=3$ the fourth-component requirement is applied before the boundary test.
\[
\begin{array}{cc|r|rr}
 C & s & \text{Cases per direction} &\text{Systems, forward/reverse}&
 \text{Maps, forward/reverse}\\\hline
 U&3&1\,995\,120 &158/165&26/34\\
 W&3&6\,982\,920 &2\,466/2\,466&44\,042/44\,376\\
 U&4&4\,284&160/160&70/70\\
 W&4&7\,854&1\,310/1\,310&78\,238/78\,422
\end{array}
\]

\section{Four points and individual ordinary contacts}
\label{sec:four}
An exceptional vertex has a contact on label $i$ if an incident edge of label $i$ reaches an ordinary vertex. Multiple such edges in one label count only once. The following conclusions are used together.
\begin{enumerate}
\item A side of size four cannot be a clique of linked vertices.
\item When $|Y|=4$, every exceptional $x$ has contacts on at least $d_0-3$ distinct labels. The reverse holds for $|X|=4$.
\end{enumerate}

\paragraph{Which sets to test.}
For the first assertion join $v$ to the 182 other vertices in $\bigcup_{u\in N_B(v)}N_B(u)$. Move a vertex with the least orbit minimum to that minimum. Choose the remaining three vertices recursively among common neighbors of the chosen ones, discarding vertices with smaller orbit minimum and previously processed choices at that level. This covers every four-clique up to symmetry.

For the second assertion suppose some $x$ has at most $d_0-4$ contact labels. Pad that list arbitrarily to $|I|=d_0-4$. All edges outside $I$ go to $Y$. Use the individual records above, which allowed even unused indices in $I$. The canonical case is excluded by the neighborhood result. Keep each remaining complete four-set and every partial three-set extended by \emph{any} other vertex. We may discard complete sets in primary neighborhoods. Normalize a set or a partial base by moving a vertex with least orbit minimum to that minimum, resolving ties by taking the lexicographically least sorted image. A normalization of a base allows all possible images of its extra vertex. This step projects the records to sets, forgetting $I$ and all information about the source. Since the sets are on the opposite side, we test them with \emph{both actions inverted}. The group of permutations still preserves every transverse label, and every primary order is tested. Primary neighborhoods and sets containing a zero-XOR transverse star of size three or four are covered by the previous results.

\paragraph{Projection check.}
Apply the tests of Section~\ref{sec:triples} starting at the computation of $D$. Only the generation of candidates in that section depended on there being three points. The set of labels at each $y$ is now the union over all four vertices. In particular we treat every shared position as unrestricted, even if three or more vertices share it. For each order a fixed color at a vertex requires a primary word supported, except at two positions, where that color is available. The union of violations over fixed vertices has at most two labels. When an order passes this necessary condition, recompute the endpoint sets on the individual relations and test for three disjoint failures as before. A surviving order with no contradiction, or a surviving configuration with no fixed color after the heavy test, would cause an assertion failure.

\begin{tbl}
\begin{tabular}{@{}lrrrr@{}}\toprule
Record direction & Clique tests & Complete tests & Partial extensions & Total\\\midrule
$W$ &92,271&153,136&817,824&1,063,231\\
$W$ reversed&92,289&153,136&817,824&1,063,249\\
$U$ &120,831&33,836&778,885&933,552\\
$U$ reversed&121,039&33,874&776,444&931,357\\\bottomrule
\end{tabular}
\end{tbl}
These are calls of \texttt{make\_test}'s returned function after the indicated skips, with repetitions allowed. Directions name the source side of the records. The clique tests too use the inverted actions. All calls return exclusion. The same function accepts five points, taking the union over all five. We use it below for specified sets of size five.

\section{Five pairwise linked exceptions}
\label{sec:cliques}
For $C=W$, no exceptional side of size at least five in a nontrivial logical of weight at most 47 can be pairwise linked. The common-neighborhood case follows from Section~\ref{sec:spheres}. Each vertex has precisely 182 other vertices linked to it, given by the nonreturning length-two transverse paths. To enumerate five-cliques, normalize a root of minimum orbit index to that index. Keep candidate vertices of no smaller orbit index. Each new vertex restricts the remaining candidates to its link neighbors, with previously processed choices removed. This lists 3,684 rooted five-cliques without a common transverse neighbor, including 180 rooted at the identity.

For each listed clique the intersection of the five link neighborhoods is empty. This excludes all larger cliques without a common transverse neighbor. Indeed, if every five-subset of a larger clique has a common neighbor then, fixing two vertices, all five-subsets containing those two have the same common neighbor by absence of four-cycles. They cover the entire clique.

Apply the available-position and color tests of Section~\ref{sec:triples} to each of the 3,684 sets. They apply to any number of exceptional vertices, since the light-projection budget and exterior vertex count do not depend on that number. For each vertex $v$ let $P_v$ be its surviving list of possible nonzero values. Try every induced primary order and relation $T$, using $S_T,D_T$ from Section~\ref{sec:spheres}. At a position $i\in T$ where $z=A_i v$ occurs only once in the listing of $S_T$, take
\[
       V_{v,i,T}=\langle h_r:B_r z\in D_T\rangle .
\]
If $P_v\cap V_{v,i,T}$ is empty, lightness forces $F_v c_i=0$. Use these indices for the packing test of Section~\ref{sec:spheres}. Success at any vertex rules out that order.

In remaining orders, choose a heavy vertex $v$ and use unshared positions where $V_{v,i,T}$ is contained in the line of the color on $A_i v\to v$. Every five-set of labels is hit at such positions by three disjoint relations. Thus all but at most four labels satisfy the heavy line conditions. The four-deletion rank test of Appendix~\ref{app:rank} forces $F_v=0$. The routine \texttt{verify\_cliques} verifies the enumeration and all these exclusions in both orientations.

In each orientation 1,992 sets pass the available-position test and 78 pass the color test. The heavy branch is needed for 48 and 46 pairs of a set and an order, respectively.

\section{Closing the surviving shapes}\label{sec:ending}
Drop the triples and impose $m+J,n+K\ge d_0+1$ on the initial table. This leaves 324 tuples, with $m\le n$.
\begin{tbl}
\begin{tabular}{@{}ccccrl@{}}\toprule
$C$&$m$&$n$&First budget&Tuples&Reduction\\\midrule
$U$&4&4&46&2&Four-clique forced\\
$W$&4&4&38&216&Two-sided charge and geometry\\
$W$&4&5&42&82&Five-clique or one-sided charge\\
$W$&4&6&45&7&Six-clique forced\\
$W$&5&5&44&17&Cover by ordinary occurrences\\\bottomrule
\end{tabular}
\end{tbl}

If two exceptional vertices meet one ordinary occurrence, they are linked. Indeed, for a fixed opposite endpoint and primary label the possible sources all lie in one transverse neighborhood. For $U$, each exceptional $y$ needs four distinct ordinary occurrences, but $k\le\lfloor(47-28)/3\rfloor=6$. Every pair must intersect, contradicting Section~\ref{sec:four}. For $W$ with $m=4$ each exceptional $y$ needs at least three ordinary occurrences. Therefore $k\le5$ forces a clique on $Y$, impossible for $n=4,5,6$. All $(4,6)$ entries have $k\le5$.

For $W$ with $n=5$ every exceptional $x$ has at least one ordinary contact. Otherwise apply the below-equality argument at that single source with an empty omitted set. Higher rank is excluded, and only the normal rank-one case of Appendix~\ref{app:rank} occurs since $H=U$. The normal case puts $Y$ in a primary neighborhood. This contradicts Section~\ref{sec:spheres}. This argument also applies in reverse when $m=5$.

\subsection{Four exceptional vertices on each side for the primary code W}
Take a minimum-weight nontrivial logical of weight at most 47.
Assume each exceptional vertex has ordinary contacts in at least
three distinct labels. Assume also that neither exceptional set
is a clique of linked vertices, and neither contains a transverse
zero-XOR star of size three or four. We derive a contradiction.

A nonlinked pair requires disjoint opposite ordinary occurrences,
since sharing a vertex at a label links the two sources. Hence
$6\le k,l\le7$. Write $j,h$ for the numbers of higher-rank vertices
on the two sides. Their active counts are at least nine, so
$j,h\le1$. On the $X$ side distribute the budget $47-24-3k-3j$
as integers $e_x$ over rank-one vertices, each at least
$\deg(x)-6$. This is possible by the degree bounds. The budget
is at most five. For a rank-one vertex with active word of weight
$a$, there are at least $2a-6-e_x$ singleton edges. Select
$s_x=6-e_x$ of these, preferentially selecting ordinary contacts.
At least $s_x-3$ selected contacts are ordinary since at most
$e_x$ occupied labels can be nonsingletons. All selected edges
from $x$ have its same transverse column.

As in the initial count group these sources by center $z$.
There are at most three sources per group. At least one exceptional
vertex cannot reach $z$ in a transverse step, so the number $o$
of ordinary occurrences used by this group is at most $l-3$.
The usual packing bounds on the numbers $p$ of exceptional destinations
hold without truncating $p$. For each group enumerate two multisets
of nonempty subsets of the group, one of size $o$ and the other
of size $p$. Each subset lists the sources using a given ordinary
or exceptional destination with their selected edges. Require
the combined occurrence count of each $x$ to be $s_x$ and its
exceptional count at most three.

\paragraph{A charge from minimality.}
Charge the opposite excess budget $47-24-3l-3h$ one unit per
selected edge after the first at each exceptional destination,
and one unit for each ordinary subset of size three, since such a
triple needs a fourth edge. For each pair of sources in the group
let $c$ count all subsets containing both and let $u,v$ count
ordinary and exceptional subsets equal to this pair. Put
$r=\max(s_x,s_{x'})+c$.

If the two columns have their sum in the transverse list, complete
the pair to the corresponding triple. Toggle its tensor stabilizer
at $z$ using the active word of the source with larger $s_x$, of
weight $a$. Its overlap is at least $r+2(a-6)+u_3$, where $u_3$
counts the $u$ ordinary destinations of degree three. Indeed all
singletons of this source contribute, as do the $c$ selected contacts
of its partner at the same labels. Each degree-three completion forces
the third edge. Minimality bounds this overlap by $3a/2$, so
$r+u_3\le9$. Thus $r>9$ forces the column sum to be missing.
For $r\le9$ charge a further $\max(0,r+u-9)$ units from the ordinary
pairs of degree at least four. This remains valid for a missing sum
because then all $u$ ordinary pairs require degree at least four.

Only one nonzero four-bit column is missing. Thus at most one pair
in a group of at most three can have $r>9$. For this pair charge
$u+\max(0,v-h)$ units. In fact at any rank-one exceptional destination
the color of an active label must be present in the list, since that
vertex also has a singleton. The missing sum therefore requires an
extra edge at each of the $v$ destinations except possibly the $h$
higher-rank ones. These additional charges are disjoint. Different
groups cannot reach the same destination in the same primary label.

\paragraph{Last configurations.}
The enumeration in \texttt{verify\_quad} minimizes the charge over
the two multisets in each group, and requires both directions to
fit their budgets. Only $(k,l,j,h)=(6,6,0,0)$ survives. Each of
the three possible profiles per direction has two groups of
sizes three and one, each using exactly three ordinary occurrences.

Let $z,w$ be the centers on the $X$ side in that order, and
$z',w'$ those on the $Y$ side. The six ordinary $y$ occurrences
are $A_i z$ or $A_i w$, three of each, and every ordinary $x$
occurrence is $A_i^{-1}z'$ or $A_i^{-1}w'$. Each ordinary $y=A_i w$
needs an ordinary $x$, by the zero-XOR star exclusion. If it meets
two ordinary $x$, it is a common transverse neighbor of $z',w'$.
At most one of the three distinct $A_i w$ can do this. Thus some
$A_i w$ meets at least two exceptional vertices, including a source
from the group at $z$. It follows that $z,w$ have a common transverse
neighbor in $X$. By symmetry $z',w'$ have a common transverse neighbor
in $Y$, preventing an ordinary $y$ from meeting two ordinary $x$.
Now each of the three $A_i w$ has exactly one ordinary neighbor and
the same two exceptional neighbors, since at most one member of the
group at $z$ can reach $w$. The two exceptional colors fix the color
$j_*$ of the ordinary edge by zero XOR. Consequently the three
distinct $A_i w$ all lie in $\{B_{j_*}z', B_{j_*}w'\}$, impossible.

\subsection{Four against five with six or seven ordinary slots}
Take $C=W$, $m=4$, $n=5$, $6\le k\le7$ in a minimum-weight logical of weight at most 47. Assume $X$ is not a clique of linked vertices, contains no zero-XOR transverse star of size three, and every $x\in X$ has an ordinary contact. Let $j,h$ count exceptional vertices of rank at least two on the two sides. The excess budgets are
\[
       e_X=47-24-3k-3j,\qquad e_Y=47-30-3l-3h.
\]
In particular $j\le1$, $1\le l\le5$ and $h\le4$. Distribute all $e_X\le5$ units over the $4-j$ rank-one sources with $e_x\ge\deg(x)-6$. Select $s_x=6-e_x$ singleton edges at each source. If its active word has weight $a$, at least $s_x+2(a-6)$ singletons exist.

Group the selected sources by center $B_{j_x}x$, where $j_x$ is their singleton color index. Group size is at most three. Each group uses $o\le l-1$ ordinary occurrences, since some $x\in X$ cannot reach that center, and that $x$ has an ordinary contact that cannot be one of these occurrences. Write $p$ for the number of distinct exceptional destinations used by the group. As before, $\sum o\le l$, $\sum p(p-1)\le20$, and any two $p$ values sum to at most six.

For each group enumerate two multisets of nonempty subsets of its members, one for the $o$ ordinary and one for the $p$ exceptional destinations. Each member must occur $s_x$ times in total. Charge $e_Y$ for all selected exceptional incidences beyond the first per destination, and one unit per ordinary subset of size three since the triple needs a fourth edge. Different groups cannot share the same destination at the same label.

For each pair in the group let $c$ count subsets containing both, and $u,v$ count respectively ordinary and exceptional subsets equal to this pair. Write $r=\max(s_x,s_{x'})+c$. If the two colors sum to a column, toggle the corresponding transverse triple at their center with the active primary word of the source of larger $s_x$. The overlap is at least $r+2(a-6)+u_3$, where $u_3$ counts degree-three completions of those $u$ ordinary pairs. Indeed all singletons of this source count, together with the partner at the $c$ common labels and the forced third edge at the $u_3$ completions. By minimality this is at most $3a/2$, hence $r+u_3\le9$. When $r\le9$ charge $\max(0,r+u-9)$ more units, valid also if the sum is missing. When $r>9$ the sum must be missing, so charge $u$. At most one pair per group can have $r>9$, since exactly one nonzero color is missing.

Minimizing these charges in \texttt{verify\_quadfive} gives only $k=6$, $j=1$, $h=0$ and a single group, with profiles
\[
 (l,(s_x),o,p,\mathrm{charge})=
 (3,(4,6,6),2,5,7),\quad(4,(4,6,6),3,5,5),\quad(4,(5,5,6),3,5,5).
\]
Every exceptional $y$ now has a singleton. Otherwise it costs at least six excess edges for six nonsingleton active labels, of which at most two were charged in this single group. Four additional units exceed the budget in all three profiles. Its rank-one image therefore has a present color. A pair with $r>9$ has a missing sum, so each of its $v$ exceptional destinations requires an extra edge at that label. Adding these $v$ units to the charge and repeating leaves no profile.

\subsection{Five exceptional vertices on each side}
Here $C=W$. Exchange sides if needed so that $k\le l$.
The count with $m+J,n+K\ge7$ leaves $k=2$ with $l=2,3,4$
or $k=3$ with $l=3,4$. We use the previous exclusions of
exceptional sets in a single transverse or primary neighborhood
and of partial records. Call a source low if it has ordinary contacts
on at most one primary label. Every source requires at least one such label.
Apply the single-source argument at the start of Section~\ref{sec:ending}
with an empty omitted set at this source, even if other sources use
ordinary labels. A source with no ordinary contact would put the
opposite set in a primary neighborhood.
Every low source gives a complete record on the opposite set.
The 48 and 56 complete sets with two possible sources from Section~\ref{sec:equality}
all fail the projection test with inverted actions.
Hence at most one source is low on each side.
A direct check of all 407,510 and 407,404 normalized complete sets
outside primary neighborhoods shows that none has four vertices
in a common transverse neighborhood. The verifier intersects the
transverse neighborhoods of every triple and checks that each common
neighbor reaches exactly those three points of the set.

If $k=2$, at least four exceptional $y$ must meet both ordinary $x$
occurrences. Their centers $A_i x$ must coincide since distinct
centers have at most one common transverse neighbor. The fifth $y$
must also meet an occurrence, forcing all five into this one
transverse neighborhood. Thus $k=3$.

Center the three ordinary $x$ occurrences at $A_i x$.
At least four exceptional $y$ have to meet at least two of the three.
With three distinct centers there are only three pairs and each
pair permits at most one such $y$. Thus some center repeats.
Every one of the four must meet that center, ruling out a low
$x$ by the complete-record test. There is a low $y$, since otherwise
all five exceptional $y$ lie in this one transverse neighborhood.
Consequently $X$ is itself among the complete sets.

The $l$ ordinary $y$ occurrences with centers $A_i^{-1} y$ must
cover each member of $X$ at least twice by transverse neighborhoods.
The same argument rules out $l=3$. With $l=4$, multiplicity at least
three forces all five vertices into one neighborhood, and multiplicities
$2,1,1$ force at least four there. Two cases remain.
\begin{itemize}
\item For four distinct centers the five points use at least five
of the six pairs. No pair can be repeated and no point can use
three centers, since that would require at least seven pairs.
Thus every center has at least two points and at least two centers
have three. The verifier enumerates centers with three points in
pairs and supplements them with two other centers having at least
two points. No such covering occurs.
\item For multiplicities $2,2$, some center meets three points and
the other two points must have a common transverse neighbor. Keeping
every complete set with this property leaves 49,246 and 49,336
sets in the two orientations after normalization.
The projection test with inverted actions eliminates all of them.
\end{itemize}

\paragraph{Conclusion.}
Every remaining shape leads to a contradiction. Hence $d_X,d_Z\ge48$.
Section~\ref{sec:witness} gives $d_Z\le48$ and $d_X\le408$.
Together with the rank computation of Section~\ref{sec:instance},
this proves the theorem.\hfill$\square$

\section{Reproducing the finite checks}\label{sec:replay}
The mathematical argument reduces the lower bound to a collection of
finite tests on integer lists, rational intervals and binary matrices.
Two programs perform these tests. Both start from the group and the
ordered local codes and reconstruct the matrices and the logical pair.
Run the following commands with Python 3.10 or later in the directory
containing the Python files (\texttt{anc/} in the source archive).
If the compressed matrices are absent, first run
\texttt{python3 -IB export\_matrices.py}. This reconstructs both
sparse matrices and checks the digests of the uncompressed rows. The programs use the standard library and require assertions.
\begin{verbatim}
python3 -IB verify_lemmas.py --parallel --json replay_lemmas.json
python3 -IB verify_distance.py --parallel --json replay_distance.json
python3 -IB check_tables.py replay_distance.json replay_lemmas.json
\end{verbatim}
Omit \texttt{--parallel} to use less memory. Each verifier must exit
successfully and print \texttt{PASS all requested checks}.
The order of progress messages can depend on the number of workers.

\paragraph{Local exclusions.}
The first verifier checks the colored and uncolored slice bounds,
small exceptional sets, repeated endpoints and linked triples.
It also records a preliminary lower bound of 37. The proof above
uses the individual exclusions in the appendices directly. Its
budget-47 enumeration covers all smaller weights, independently
of that intermediate bound.

\paragraph{Global exclusions.}
The second verifier includes the additional six-endpoint test in
Appendix~\ref{app:rank} and the remaining geometric exclusions.
It does not repeat the full first stage. Both stages are required
for the certificate. The field \texttt{lower\_bound\_proof.shapes}
of the second output contains 2,536 candidate tuples.
The field \texttt{tight\_shapes} contains the 324 remaining after
the exclusions through Section~\ref{sec:equality}. Direction indices
$0,1,2,3$ stand for $Z$, reversed $Z$, $X$ and reversed $X$.
For four- and five-point records the index refers to the source
direction. A positive count called \texttt{surv} records cases
passed on to a later test.

\subsection{Audit guide}
\begin{tbl}
\setlength{\tabcolsep}{3pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}\toprule
Question & Main routine or output & Scope\\\midrule
Do the checks commute? & \texttt{complex\_grids}, \texttt{audit\_css} & All 479,808 columns\\
Why is 48 attained? & \texttt{logicals} & Two supports and their parity\\
Where did we search? & \texttt{verify\_targeted} & 39,060 restricted domains\\
Which sizes need checking? & \texttt{verify\_shapes47} & 2,536 tuples at 47\\
Which labels are forced? & \texttt{verify\_tight}, \texttt{verify\_tight\_high} & Both sides, both types\\
Can one side have size three? & \texttt{verify\_triples} & Including linked $U$ triples\\
Can one neighborhood suffice? & \texttt{verify\_spheres} & Both generator graphs\\
Can one more vertex suffice? & \texttt{verify\_outlier}, \texttt{verify\_last\_heavy} & Shared neighborhoods for $W$\\
Can four points contain a star? & \texttt{verify\_star\_four} & Zero-XOR sets of size 3 or 4\\
Can the four points be linked? & \texttt{verify\_four\_cases} & Cliques and individual records\\
Can five or more be linked? & \texttt{verify\_cliques} & $W$ only\\
Which incidence counts fit? & \texttt{verify\_quad}, \texttt{verify\_quadfive} & Minimum-weight toggles\\
Can four centers cover five? & \texttt{verify\_five\_coverage} & Surviving records for $W$\\\bottomrule
\end{tabular*}
\end{tbl}

\paragraph{Independent checks of the data.}
The commands \texttt{python3 -IB check\_exports.py} and
\texttt{python3 -IB compare\_rows.py} check the exports and
reconstruct the sparse rows, respectively. In the two compressed
files under \texttt{matrices/}, the first line gives the numbers
of rows, columns and nonzero entries. Each subsequent line is
the increasing list of column indices for one row. The independent
reader checks the manifest when supplied, weights, degrees, both witness
syndromes and the single common qubit. Either main verifier accepts
\texttt{--export-dir rebuilt} to generate these matrices afresh.
Checking the tables and matrices alone does not perform the geometric
exclusions.

\clearpage
\appendix
\section{Geometry of the two orientations}\label{app:geom}
Use the primary and transverse actions of Section~\ref{sec:notation}.
These tests are made separately for the two operator types and the
reversed incidences.

\paragraph{Finite geometric tests.}
The verifier checks that on either side of either generator graph
two distinct vertices have at most one common neighbor. This also
holds in any fixed primary slice, by the relabeling $x\mapsto A_i x$.
In the full incidence graph from $x$ to $y$, the list of
multiplicities over the opposite vertices satisfies one of two rules
at every vertex.
\begin{itemize}
\item[$\bullet$] Every multiplicity is at most two, with at most one exception
of multiplicity three.
\item[$\bullet$] One diagonal pair has multiplicity 14 and all others have
multiplicity at most one. Call this pair heavy.
\end{itemize}
Each orientation has 24 heavy pairs. For a heavy pair, write $j=\pi(i)$
for its permutation of labels. After deleting \emph{any} two primary
labels, the equations
\[
 F c_i\in\langle h_{\pi(i)}\rangle
 \quad\text{for all remaining }i
\]
have only the zero solution. Indeed, for a pivot coordinate $t$ with
$h_{\pi(i),t}=1$ impose
$(F_u+h_{\pi(i),u} F_t)c_i=0$ for each row $u\ne t$.
All $24\binom{14}{2}=2184$ binary systems per orientation have rank
20, the full number of entries of $F$. The same exclusion holds for
fewer deletions. This test uses the actual column ordering.

\paragraph{Rank convention.} The rank of an exceptional vertex means the binary rank of its map. If the rank is at least two, its number of active labels $i$ with $F c_i\ne0$ is at least the minimum union size of two distinct nonzero primary words. These minima are 11 for $U$ and 9 for $W$ by enumeration. A rank-one map has the same nonzero color at every active label.

\section{Ordinary supports in a single slice}\label{app:slice}
\paragraph{A uniform slice bound.}
In the bipartite double cover of the degree-14 right Cayley graph, every nonempty subgraph of minimum degree at least three has at least eleven vertices on one side and hence at least 33 edges. Inversion gives the same statement for the left cover. This assertion concerns arbitrary subgraphs, with no color constraints.

\emph{Proof.}
Suppose there are at most ten vertices per side. Root at a vertex of degree at least four if one exists, and otherwise at any vertex. Side exchange and translation move it to the left identity. The 182 nonreturning two-step walks from the identity have distinct endpoints, so there are no four-cycles anywhere. Select three root neighbors $T$ and, under each, two further neighbors other than the root. These three pairs (arms) give six distinct leaves $L$. Enumerate the first-layer triples modulo the 24 conjugations preserving the generators (18 representatives), then all $\binom{13}{2}^3$ choices of pairs per representative.

For a vertex $x$, write $N(x)$ for its ambient neighbors. For $y\notin N(1)$ put $h_y=|N(y)\cap L|$ and $s=\sum_y\max(0,h_y-1)$. Select two further edges from each leaf. None can return to another root neighbor, by absence of four-cycles. These 12 edges require at least $12-s$ distinct destinations. Thus $s\ge5$ in general and $s\ge6$ if a fourth arm exists. A safe preliminary upper bound on $s$ counts pairs of leaves from different arms with a common neighbor, since $h-1\le\binom h2$ for $h\ge1$. Of the enumerated choices 330 satisfy $s\ge6$. For each, trying all remaining neighbors and all child pairs gives no fourth arm with $s\ge6$ on each of its three new triples. This rules out every noncubic subgraph.

Now every vertex has degree three. The three vertices of $T$ are saturated. At most three further left vertices can occur. Each such vertex has six distinct two-step partners, none the root and at most two outside $L$. Hence some incident neighbor meets two leaves. Start with all extra left candidates having a neighbor outside $T$ meeting two leaves. Retain a right vertex outside $T$ only if it touches at least three current left vertices among the leaves and candidates. Reject the branch if a leaf has fewer than two retained neighbors. Otherwise discard candidates with fewer than three retained neighbors and repeat. These deletions preserve every possible completion. The 5,535 choices with $s\ge5$ all fail, with 5,337, 188, and 10 failures on the first, second, and third passes, respectively. The integer enumeration is implemented in \texttt{verify\_slice33}.\hfill$\square$
\subsection{The colored slice bound}
For either displayed column list, use the label $b$ at both endpoints of an edge $x\longrightarrow xs_b$ in the bipartite cover. A nonempty support with vanishing incident color XOR at every vertex has at least 48 edges. Translation preserves these colors. Exchanging sides inverts labels, so the noncubic verification includes the inverted lists. Inversion of group elements also identifies a left slice with a right slice with inverted labels.

\emph{Proof.}
Suppose there are at most 47 edges. Projectivity gives minimum degree three after removing isolated vertices, hence at most 15 vertices on each side. We use the preceding uncolored bound and the absence of four-cycles.

\subsection{Cubic supports}
Root on the left. Choose a zero-XOR triple and complete a zero-XOR triple at each of its three neighbors. This fixes three pairs of leaves. If no six-cycle occurs, the 12 next edges out of these leaves have distinct destinations, exhausting the right side. There are then eight remaining left vertices. Each must touch the destinations of all three arms, since touching one arm twice makes a cycle of length four or six. Even allowing every ambient destination of each arm, the number of left vertices outside the rooted tree that can do so by a zero-XOR triple is at most four for $U$ and one for $W$.

Otherwise root on a six-cycle and choose a common destination of two leaves in distinct arms, including both edges. Whenever two edges meet, their colors force the unique third color. Reject missing colors, degrees above three and either side exceeding 15 vertices. At a remaining degree-one vertex branch over all incident zero-XOR triples. To prune, let $a$ be the number of degree-one vertices on a side and $b$ the number of known opposite vertices. Let $i$ count available edges from these $a$ vertices to known opposite degree-one vertices. For each unknown opposite site let $h$ count its ambient contacts with the $a$ vertices. At least
\[
 b+2a-i-\sum\max(0,h-1)
\]
opposite vertices are required. Reject a value above 15 on either side. The finite recursion has no cubic completion.

\subsection{Noncubic supports}
Call vertices of degree at least four high. Some high vertex has at least two cubic neighbors. Otherwise the high vertices induce a graph of minimum degree at least three. By the preceding uncolored bound one side has at least eleven high vertices, hence exactly eleven. Let $h$ count opposite high vertices and $e$ the high-to-high edges. No two vertices can have two common neighbors. Counting ordered pairs of opposite high neighbors gives
\[
 66+6(e-33)\le h(h-1),\qquad
 e\ge44-3\left\lfloor(47-4h)/3\right\rfloor.
\]
Indeed each of the eleven induced degrees $j\ge3$ contributes $j(j-1)\ge 6+6(j-3)$, and every opposite cubic vertex absorbs at most three edges. The first inequality and $e\ge33$ give $9\le h\le11$, and each value contradicts the second inequality.

Root at a high vertex maximizing its number of cubic neighbors, capped at $c=4$. Select $c$ cubic neighbors and $4-c$ high ones. A cubic arm has its two children fixed by a choice of incident zero-XOR triple. Take three children from each high arm. For $c=2$ choose these to include a high child in each, possible by maximality of $c$. There are at most $B=11$ available destinations beyond the root neighbors. Reduce $B$ to ten if the four selected root labels have nonzero XOR (a fifth neighbor is required). Also reduce it to ten for $c=2$ if either high arm has nonzero XOR on its four specified edges. In this last case the two high neighbors contribute at least three excess degrees beyond degree three, leaving at most $\lfloor(47-3)/3\rfloor=14$ vertices on that side.

For each ambient destination meeting $h$ selected leaves charge $12/h$ per used leaf edge. The charge is integral since $1\le h\le4$, with at most one leaf from each arm. Its total cannot exceed $12B$. A cubic leaf pays at least its cheapest legal pair cost, a high leaf at least the sum of its three cheapest costs. Use the smaller for an unspecified leaf. The verifier exhausts the arm choices using this bound. To omit impossible choices, $r$ required edges need at least $r-B$ cross-arm leaf pairs with a common destination, since no four-cycle occurs and $h-1\le\binom h2$. For $c=2$ first retain two leaves in each high arm, the designated high leaf and one of its two companions. All four choices must pass the pair test for $r=18$ and the charge test allowing either leaf of each high arm to be high. Bit masks record the compatible choices before restoring all ten leaves. For $c=3$ both the full set of nine leaves and every eight-leaf subset formed by omitting one child of the high arm must pass the pair test.

Only equality at $B=11$ with four cubic arms survives the charge test. Every leaf must realize its minimum with a cubic pair. Enumerating the minimizing pairs leaves only choices filling all eleven destinations or exceeding the limit. In the former case no further left vertex touches three of them. The four root neighbors are saturated, yet 16 leaf edges cannot supply the required 33 incidences. This proves the bound.\hfill$\square$

\section{Projecting onto one transverse graph}\label{app:projection}
We exclude zero or one exceptional vertex on either side through weight 47, with no restriction on the opposite side. Choose the side with at most one exception as $x$, reversing both actions if needed. Write $f_i$ for the binary edge set of slice $i$, after aligning $x$ to $z=A_i x$. All fourteen slices now use the \emph{same} transverse edges $z\to y=B_j z$, retaining their colors $h_j$. For each $T$ with $\sum_{i\in T} c_i=0$ take the symmetric difference
\[
 f_T=\bigoplus_{i\in T} f_i.
\]
Every $y$ has zero color XOR in $f_T$, since its contraction is linear in $c_i$. The weight is at most the total on the selected labels.

\paragraph{No exceptional $x$.}
Every $z$ has zero color XOR as well, so the colored-slice bound of Appendix~\ref{app:slice} forces $f_T=0$. All relations $T$ are allowed, hence the fourteen values at each transverse edge form a word in $C$. At each $z$ the local matrix also has rows in $H^\perp$, by zero $x$ contractions slice by slice. These matrices belong to $C\otimes H^\perp$, exactly the tensor stabilizers at the aligned corners.

\paragraph{One exceptional $x$.}
Denote its nonzero map by $F$. The only possible nonzero contractions on the $z$ side of $f_T$ occur at the distinct vertices $A_i x$ for $i\in T$, with values $F c_i$. Use relations of size three or four. We claim that if $0<|f_T|<18$, it is one star centered at $y$.

Indeed, there are $t\le5$ occupied $y$ vertices, each of degree at least three. Any occupied $z$ with zero contraction uses at least three of these $t$ vertices. Such triples meet pairwise in at most one point by absence of four-cycles, so their number is bounded by $0,0,1,1,2$ for $t=1,2,3,4,5$, respectively. Three triples would require at least six points. For $t=2$ the two $y$ neighborhoods require at least five $z$ vertices, and for $t\ge3$ any three require at least six. As at most four $z$ contractions are nonzero, this rules out $t=2,3,4$. For $t=5$ the only possibility is two zero-contraction triples meeting at one $y_*$. The other two members of the first triple must use disjoint pairs of the four remaining $z$ vertices. This leaves no third neighbor for $y_*$. The claim follows.

Call an active label ($F c_i\ne0$) bad if it cannot occur in such a star. The star must use at least three different labels leading from $x$ to the same $y$. At a nonheavy $x$ there is at most one such triple. A rank-one $F$ cannot realize it, since its three colors would have to be distinct. Higher rank activates at least nine labels, leaving at least six bad labels. At a heavy pair with permutation $\pi$, every active label with $F c_i\ne h_{\pi(i)}$ is bad. Even after deleting any four labels, the remaining conditions $F c_i\in\langle h_{\pi(i)}\rangle$ have full rank 20. The verifier checks all $24\binom{14}{4}=24024$ systems in each orientation. Thus in either case at least four labels are bad.

For any four prescribed labels there are three pairwise disjoint relations of size three or four, each containing one of the prescribed labels. The verifier lists 105 relations for $U$ and 50 for $W$. Of the 364 triples of prescribed labels, respectively 364 and 360 allow the three disjoint extensions, and every four-set contains an extendable triple. Apply this to four bad labels. Each of the three projected chains is nonempty and cannot be a star, so their combined weight is at least $3\cdot18=54$. Disjointness gives the contradiction.

\paragraph{Why disjointness matters.} Different slices may cancel after projection. This only lowers the cost of a projected chain. If the label sets $T_1,T_2,T_3$ are pairwise disjoint, then $\sum_b|f_{T_b}|\le\sum_i|f_i|$. The right side counts each original qubit once. Whenever the three separate lower bounds sum above the budget we have a contradiction.

\subsection{Two exceptional vertices on one side}
Suppose the two exceptional vertices on the chosen side are $x,v$. We again use the aligned sums $f_T$ and relations of size three or four. Define
\[
 S=\{A_i x,A_i v:0\le i<14\}.
\]
In $f_T$ all $y$ and all $z$ outside $S$ have zero contraction. Call a chain light if its weight is at most 15. We bound the possible $y$ occurring in \emph{any} light chain with these zero contractions, independently of $T$.

\paragraph{Enumeration of possible $y$.}
A light chain uses at most five $y$ vertices. At most two occupied $z$ lie outside $S$, by the same triple packing used above. With two, both have degree three and their neighborhoods meet in exactly one $y_*$. At each $y$ let $M_y=\{j:B_j^{-1}y\in S\}$. Form a superset $K$ of the possible $y$ as follows.
\begin{enumerate}
\item If $M_y$ contains a nonempty zero-XOR subset of colors, include $y$ in $K$. This covers $y$ with no incident edge from outside $S$.
\item For each $z\notin S$, list all $(y,j)$ with $y=B_jz$ and $h_j$ in the span of the colors of $M_y$. Such pairs require $|M_y|\ge2$ by projectivity. These are candidates when $y$ has just one incident edge from outside. If this list has a nonempty zero-XOR subset, include its entire list of $y$ in $K$. This covers the case of one exterior $z$.
\item For two exterior vertices take any two entries of the first list. Their colors determine the third color by XOR, hence the candidate $y_*$. Require $M_{y_*}\ne\varnothing$, since it needs a third edge. Check whether another exterior vertex reaching $y_*$ has two list entries whose colors sum to the color of its edge to $y_*$. If so include the first two $y$ and $y_*$ in $K$. Both orders are tested. These necessary conditions retain all possibilities.
\end{enumerate}

\paragraph{The exclusion test.}
At $z=A_i x$ put $V_i(x)=\langle h_j:B_jz\in K\rangle$. Allow the full color space if $z$ is also a neighbor of $v$, which happens at most once. For every relation $T$ containing $i$, lightness requires $F_x c_i\in V_i(x)$, since at an unshared $z$ the left contraction is exactly $F_x c_i$. Define $V_i(v)$ similarly. Call a violation a bad label. Four bad labels at one vertex imply three disjoint relations with weight at least 16 each, contradicting the budget of 47. Three suffice unless they form one of the unextendable triples in the preceding packing test.

For each vertex let $q$ count nonzero spaces $V_i$ and let $b$ be the greatest number of them containing a common nonzero vector. If $d_1,d_2$ are the minimum support sizes of one- and two-dimensional subcodes of $C$, the number of bad labels is at least $d_1-b$ for rank one and $d_2-q$ for higher rank. These support sizes are $(7,11)$ for $U$ and $(6,9)$ for $W$ by direct enumeration. We use the following tests, stopping as soon as one applies.
\begin{itemize}
\item If $q\le d_1-4$ at either vertex, four bad labels follow.
\item If both are heavy and $K\subseteq\{x,v\}$, the verifier checks that the opposite center can only be reached at a shared $z$. At either vertex the heavy rank test after deleting any four labels allows one shared position and still forces at least four bad labels.
\item If $\min(d_1-b,d_2-q)\ge4$ at either vertex, the color count suffices.
\item For the remaining pairs the same count gives at least three bad labels. For each unextendable triple, impose $F c_i\in V_i$ outside that triple by annihilating $V_i$ with all orthogonal vectors. The binary systems have full rank 20, so that triple cannot contain every bad label.
\end{itemize}

\subsection{Coverage of the pair test}
To reduce the pair count, propagate each of the 24 possible images of the identity given by heavy vertices along the $B$ edges, preserving their labels. For each resulting permutation $t$ verify $t B_j=B_j t$ and $t A_i=A_{\pi(i)}t$ for a permutation $\pi$. Put $o(x)=\min_t t(x)$ and verify $o(t(x))=o(x)$. Order the two exceptions so that $o(x)\le o(v)$ and map the first to its minimum. It suffices to check every pair with $x=o(x)$, $o(v)\ge x$, $v\ne x$. For the final rank test the original $c_i$ is paired with $V_{\pi(i)}$ for each of the 24 permutations. Thus no symmetry of $C$ is assumed. In either direction the counts for each type are
\[
\begin{array}{c|rrrr|r}
 C&\text{Support}&\text{Heavy}&\text{Color}&\text{Rank}&\text{Total}\\\hline
 U&125922&23&25&0&125970\\
 W&125106&23&821&20&125970
\end{array}
\]
This eliminates two exceptions on either side through weight 47.

\subsection{Three exceptional vertices forming a transverse star}
Assume the exceptions on one side are precisely $X=\{x_1,x_2,x_3\}$ where $B_{j_k} x_k=c$ for one center $c$ and $\sum_k h_{j_k}=0$. We show every such word of weight at most 47 is a stabilizer. No condition is placed on the opposite exceptions. Throughout this proof use relations $T$ of size three, four \emph{or five}. In both primary lists any prescribed triple of labels admits three pairwise disjoint relations through its respective members, by direct enumeration.

Put $S=\bigcup_k\{A_i x_k:i=0,\ldots,13\}$ and $\tau=(h_{j_1},h_{j_2},h_{j_3})$. View $F=(F_{x_1},F_{x_2},F_{x_3})$ as a linear map into three copies of the color space. The target conclusion is
\[
                       F c_i=\alpha_i\tau\quad\text{for every }i,\qquad \alpha\in C.
\]
Each $y_i=A_i c$ has a canonical zero-XOR triple from $z_{ik}=A_i x_k$ with colors $h_{j_k}$, by commutation. In an aligned sum $f_T$ with at most 15 edges, every exterior $z\notin S$ has zero contraction. As in the two-exception test, form the set $E$ of possible $y$ incident to exterior edges by the one- and two-exterior-vertex tests. Let $K$ contain $E$ and every $y$ for which the space of zero-XOR subsets on $M_y$ has dimension greater than $\mathbf 1_{y\in\{y_i\}}$. Thus all contributions outside $K$ are sums of canonical triples.

\paragraph{Local subspaces.}
Let $V_i$ be spanned by $\tau$ and the vectors carrying $h_j$ just in component $k$ whenever either $B_j z_{ik}\in K$ or $z_{ik}$ occurs under two different primary labels. If $i\in T$ and $|f_T|\le15$, then $F c_i\in V_i$. Indeed at every unshared position the contraction equals $F_{x_k} c_i$. Contributions at those positions from outside $K$ are either zero or the restriction of the same canonical triple. Shared positions have unrestricted components in $V_i$. Consequently at most two labels violate these subspace conditions, since three violations give disjoint relations costing $3\cdot16$ edges.

Call a position marked if it is shared or touches $K$ in at least one component. Unmarked spaces are the star line. If at most $d(C)-3$ positions are marked, every functional vanishing on $\tau$ gives a word of $C$ of weight at most $d(C)-1$, hence zero. More generally, omit $d(C)-3$ marked positions in every possible way. Intersect the spans of the remaining marked spaces, obtaining $L$. Then $\operatorname{im}F\subseteq L$ by applying the same argument to each functional killing one span. The verifier implements the intersection by summing annihilators. Replace each $V_i$ by $V_i\cap L$ and repeat for at most three rounds. All spaces retain $\tau$.

\subsection{Completing the star test}
If $L$ is still larger than the line, work modulo $\langle\tau\rangle$ by choosing a complementary basis. For each primary permutation $\pi$ from the two-exception reduction, impose $F c_i\in V_{\pi(i)}$ except for any two labels. Enumerate all nonzero maps in the resulting binary nullspaces, removing duplicates for a fixed permutation and star. The verifier branches on omitting or including each condition and prunes when the rank leaves no nonzero solution.

For each remaining map place the three components of $F c_i$ at $z_{\pi(i),k}$ in a vector indexed by $S$, with color-vector entries. For every relation $T$ sum these vectors over $i\in T$. A light $f_T$ requires that sum to lie in the following linear space of boundary values. Include all canonical triples as generators, so the choice of lift of the map is immaterial. For $y\in K\setminus E$ include all zero-XOR subsets on $M_y$, placing their colors at the corresponding $z\in S$. For $y\in E$ allow each of its internal edges independently. These generators contain the internal boundary of every light chain by construction. In every tested case three disjoint relations fail membership, a contradiction.

The center $c$ is moved to one of 102 representatives using the same color-preserving permutations. Each zero-XOR triple of transverse labels is tested. The successive counts are
\[
\begin{array}{c|rrrr}
 &\text{Stars}&\text{Span tests}&\text{Linear systems}^{*}&\text{Nonzero maps}\\\hline
 X&816&50&24&0\\
 X\text{ reversed}&816&34&24&0\\
 Z&2856&547&84&432\\
 Z\text{ reversed}&2856&547&84&464
\end{array}
\]
Here $^{*}$ counts stars reaching the linear systems, before trying the 24 permutations and choices of omitted labels. This proves the target conclusion, with $\alpha\in C$ obtained by applying a functional taking value one on $\tau$.

\paragraph{Removal within the weight budget.}
Toggle the tensor stabilizer at $c$ with primary word $\alpha$ and transverse triple $\{j_1,j_2,j_3\}$. Its aligned slices are the canonical triples on $\operatorname{supp}\alpha$. This clears all $x$ contractions and leaves the $y$ contractions unchanged. A relation $T$ with $2|T\cap\operatorname{supp}\alpha|\le\mathrm{wt}(\alpha)$ now gives an ordinary chain of weight at most
\[
 47-3|\operatorname{supp}\alpha\setminus T|+3|T\cap\operatorname{supp}\alpha|\le47,
\]
since every active slice originally used at least one qubit at each of the three exceptional vertices. The colored-slice bound forces this chain to be empty. For every $\alpha\in C$ the eligible relations span $C^\perp$, as checked by binary ranks. Thus the toggled word is a stabilizer by the zero-exception argument, as is the original word.

\section{The ordinary-label inequality}\label{app:rank}
Consider a nontrivial logical of weight at most 47. Use the
exceptional sets $X,Y$ and counts $m,n,J,K$ of
Section~\ref{sec:count}, with $m,n\ge3$ by Appendix~\ref{app:projection}.
We prove $n+K\ge d_0$ for $d_0=d(C)$.
Suppose $n+K\le d_0-1$. Then
\[
 n\le\min(d_0-1,\lfloor47/d_0\rfloor)
 =\begin{cases}5& C=W,\\6& C=U.\end{cases}
\]

\subsection{Excluding rank at least two}
Fix one exceptional $x$. We show that $F_x$ has rank one. Temporarily ignore all labels with ordinary $y$. Every edge at the other labels ends in $Y$. Among those edges let $t$ be the number of endpoints used at least twice, and write $v_i$ for the color XOR just from these repeated endpoints at label $i$, taking zero at ignored labels.

The true vector $(F_x c_i)_i$ and the vector $(v_i)_i$ disagree on at most
\[
             K+n-t\le b=d_0-1-t
\]
labels. Indeed, each of the other endpoints contributes at most one edge. For rank at least two the support of the true vector has size at least $d_2$, the minimum union size of two distinct nonzero words of $C$. Enumerating all pairs gives $d_2=9$ for $W$ and $11$ for $U$.

\paragraph{Heavy vertex.}
If $x$ has a heavy opponent, at most $K+n-1\le d_0-2$ positions may escape the heavy permutation constraints when that opponent is used. If it is absent, $K+n<d_0$ already precludes a nonzero map. With the opponent present, all the binary systems after deletion of $d_0-2$ labels have rank 20. This is checked at $24\binom{14}{d_0-2}$ systems per orientation.

\paragraph{Other vertices.}
The diagonal multiplicities imply at most $2t+1$ contributing edges, so
\[
                2t+1\ge d_2-b,\qquad t\ge d_2-d_0 .
\]
Thus $3\le t\le5$ for $W$ and $4\le t\le6$ for $U$. The verifier selects $t$ buckets of size two or three from the list of neighbors of $x$ grouped by endpoint. It uses both edges of each pair and either two or three of any triple. If fewer than $d_2-b$ primary labels occur, the selection is discarded.

For each bit of $v_i$ separately, retain all words of $C$ within Hamming distance $b\le2$ of that bit row. Take the Cartesian product of the retained lists. Any candidate for the true vector must appear here, and its bit rows have rank equal to the rank of $F_x$ because the columns $c_i$ span. No tuple of rank at least two has union of error positions of size at most $b$. The numbers of bucket selections reaching the bit test for $t\le5$, in each orientation, are
\[
\begin{array}{c|rrr}
 & t=3&t=4&t=5\\\hline
 W&2304&105072&259488\\
 U&0&576&27360
\end{array}
\]

The remaining case has $C=U$, $t=n=6$, $K=0$ and $b=0$.
In each direction 45,792 selections meet at least eleven labels.
The second verifier finds no solution of rank at least two
with all bit rows in $U$ and zero discrepancies. This is precisely
the rank range under consideration.

This finishes the higher-rank part. It suffices to eliminate simultaneous rank one at every exceptional $x$.

\subsection{The repeated-neighbor test at rank one}
For this subsection alone, let $J$ denote the set of $K$ labels with an occupied ordinary vertex on the $y$ side. We prove
\[
 n+K\ge d_0
\]
using the higher-rank exclusion above. Interchanging sides gives its companion. Indeed, if $n+K<d_0$, every $x\in X$ has rank one. Let $h$ be the unique nonzero value of its contraction. Its set of active labels is the support of a nonzero word of $C$.

At $x$ discard the labels in $J$. Every remaining edge goes to $Y$. Call a $y$ repeated if at least two of these edges reach it, and let $t$ count the repeated vertices. Form $v_i$ by XOR of the colors $h_j$ of just the edges going to repeated vertices in label $i$. Put $v_i=0$ on $J$. At most $n-t$ further edges are available, so
\[
 c=\#\{i:v_i=h\}\ge d_0-K-(n-t)\ge t+1.
\]
For a fixed $y$ the incident colors are distinct, so $t\ge2$. The verifier checks the following facts on the given graph and lists. First $c\le t+1$. Thus equality holds throughout, $n+K=d_0-1$, the active word has weight $d_0$, every label in $J$ is active, and the $n-t$ remaining vertices must each repair a distinct label to value $h$. In particular every $v_i\notin\{0,h\}$ requires $v_i+h$ to occur in the transverse list.

\paragraph{Finite classification.}
For each $x$, group pairs $(i,j)$ by $y=B_j A_i x$, retaining groups of size at least two. A heavy row has just one such group. Otherwise choose $2\le t\le d_0-1$ groups and take at least two pairs in each. There is at most one triple, so this takes at most $2t+1$ pairs. A value occurring $t+1$ times leaves at most $t$ other nonzero values, so lists with more than $t+1$ distinct nonzero values can be skipped. Count $v_i$ directly and test every repeated nonzero value $h$ of multiplicity $>t$. For these tests we may freely permute the primary labels, since we use only equality of their indices. Both orientations together give 203 lists of groups after the reordering in \texttt{repeat\_patterns}. After testing $c\le t+1$ and imposing the repair condition, the following are exhaustive.

\emph{Normal case.} Each repeated vertex receives one edge of the same transverse label $j$ with $h_j=h$ and one further edge in a common primary label $i_*$. This label differs from the $t$ direct primary labels. All $n-t$ repairs are also direct edges of color $h$. Thus $Y\subset N_A(z)$ for $z=B_jx$, with $N_A(z)=\{A_i z\}_i$. Two such $x$ would give the same $z$ by absence of four-cycles. The active word has support
\[
 J\cup\{i:A_i z\in Y\}\cup\{i_*\}.
\]
Two such supports differ in at most two positions and must coincide by $d_0\ge6$, so $i_*$ is common too. Now $N_B(A_{i_*}x)$ meets $N_A(z)$ in the $t$ repeated vertices and in the additional vertex $A_{i_*}z$. There is at most one vertex $u$ with $|N_B(u)\cap N_A(z)|\ge3$, by the diagonal multiplicity test and inverse closure. Thus $A_{i_*}x$ and hence $x$ are unique.

\emph{Special case.} Only $H=W$ permits this case. Here $t=2$ and $h=h_{10}$. The two repeated groups have transverse labels $\{0,10\}$ and $\{4,9,10\}$. Labels $0,9$ share their primary index, and the two edges of label $10$ use distinct other primary indices. Label $4$ requires a repair of label $3$ in a fourth primary index. All other repairs have label $10$. Thus at least $n-1$ vertices of $Y$ lie in $N_A(B_{10}x)$. For $n\ge4$, two such $x$ give at least two common neighbors, so must coincide. For $n=3$, \texttt{special\_centers} enumerates $x$ and the shared index, finds the two direct indices and repair index by lookup, and requires the four indices to lie in a weight-seven word of $U$. The two orientations give eight and zero possible unordered triples $Y$, respectively, with each triple determining $x$ uniquely.

There are at most two exceptional vertices on the $x$ side, contradicting $m\ge3$. This proves the inequality.

\section{The linked triples}\label{app:linked}
After exchanging sides if needed, assume $C=W$, $H=U$ and that $X$ consists of three exceptional vertices of which one is linked to the other two. We show that every such kernel word of weight at most 47 is a stabilizer.

A transverse star with zero color XOR was settled in Appendix~\ref{app:projection}. For every other linked triple assume a kernel word of weight at most 47 exists. Call a relation $T$ inexpensive if its projected chain $f_T$ has at most 15 edges. Three disjoint relations cannot all be expensive, as their chains would require at least $48$ original edges. We use all 114 relations of sizes three through five. Each of the $\binom{14}{3}$ prescribed triples extends to three disjoint relations. Hence at most \emph{two labels in total} can each force every relation containing that label to be expensive, even if different exceptional vertices force different labels.

\subsection{Where a projected edge can occur}
Let $S=\bigcup_{x\in X}N_A(x)$, where $N_A(x)=\{A_i x\}_i$. An inexpensive projection uses at most five $y$ vertices. Again each occupied $z\notin S$ uses at least three such vertices. There are at most two such $z$ by the triple packing argument. The following three tests give a superset $D$ of the possible $y$.
\begin{enumerate}
\item At a vertex $y$ put $M_y=\{j:B_j^{-1}y\in S\}$. Include $y$ if its colors in $M_y$ have a nonempty zero-XOR subset.
\item At each exterior $z$ collect $(y,j)$ with $B_jz=y$ and $h_j$ in the span of the colors of $M_y$. If those collected colors have a nonempty zero-XOR subset, include all the associated $y$.
\item If two exterior vertices occur, their triples share one $y_*$. All five $y$ have degree three. For each of the two exterior vertices, try two collected edges from the preceding test. Their color XOR fixes the third edge. Require the same third endpoint $y_*$ and require that the XOR of its two exterior colors occur in $M_{y_*}$. Include all five vertices from each such choice.
\end{enumerate}
The first two tests need only examine $y$ with $|M_y|\ge2$, by projectivity. Refine the possible internal edges as follows. With no exterior edge at $y$, the color of each used edge must lie in the span of the \emph{other} internal colors there. With just one exterior vertex, it uses a zero-XOR subset of size three through five of its collected entries. For every such subset allow all the internal edges at its $y$ vertices. For each candidate from the third test, allow all internal edges at its five vertices. Take the union.

For each $x\in X$ and each label $i$, let $V_i(x)$ be the span of the allowed colors incident to $z=A_i x$, taking the entire color space if another $x'$ can reach $z$ by a primary step. In an inexpensive projection containing $i$ we must have $F_x c_i\in V_i(x)$. This follows by reading the contraction at $z$ if unshared, and holds automatically otherwise. At most two indices can violate any of these necessary conditions across all $x$.

\subsection{Reducing the possible images}
First use all edges to $D$ and then the refined internal edges. For each $x$ start with all 15 nonzero four-bit values as possibilities for the nonzero values of $F_x$. Repeat the following restrictions with current set $P$.
\begin{itemize}
\item If fewer than seven spaces $V_i(x)$ meet $P$, rank at least two is impossible. It would need at least nine active indices, of which at most two can violate membership. In the remaining rank-one case retain only values occurring in at least four spaces, since any nonzero word uses at least six positions.
\item Otherwise, if a linear functional is nonzero on $P\cap V_i(x)$ for at most three indices, its composition with $F_x$ yields a word supported in at most $3+2=5$ positions. This word is zero, so restrict $P$ to the kernel of that functional. Stop at a fixed point or after the rank-one test.
\end{itemize}
An empty list contradicts exceptionality. If a list contains a single value $h$, the full contraction has the form $h\alpha$ for a nonzero $\alpha\in C$.

\paragraph{Exact enumeration.}
Normalize the vertex linked to both others by the 24 symmetries from Appendix~\ref{app:projection}. From each of 102 representatives the 182 nonreturning transverse two-step paths have distinct endpoints. Choose an unordered pair of them, allowing repeated coverage when all three vertices can be the root. The counts in either orientation are
\begin{center}
\begin{tabular}{@{}lr@{}}\toprule
Test & Count\\\midrule
Rooted configurations, $102\binom{182}{2}$&1,680,042\\
Zero-XOR stars handled separately&8,568\\
Other triples with at least three possible positions at each vertex&80,282\\
After the first rank-one restriction with all edges to $D$&4,829\\
After refinement and restriction of the images&1,007\\\bottomrule
\end{tabular}
\end{center}
The initial test for three possible positions is deliberately weak. If $D$ is empty, at most two positions can be shared at any $x$, one with each other vertex.

Fifteen of the 1,007 triples consist of three heavy vertices with $D=X$. The verifier checks that a position reaching another of those centers is shared. At each $x$ delete at most two shared labels and two violations. The heavy four-deletion test then forces $F_x=0$.

In each of the remaining 992 triples at least two vertices have a unique possible color. Try every induced permutation $\pi$ of the primary positions. For each such vertex enumerate all 31 nonzero words $\alpha$ and record the set of failures of
$h\alpha_i\in V_{\pi(i)}(x)$. The union of the failure sets for the chosen words must have size at most two. Exactly 90 combinations of a rooted triple and a permutation survive per orientation.

\subsection{Recomputing the allowed positions for each relation}
In the last 90 cases we know that at least two of the exceptional vertices each have a fixed nonzero color. For each such vertex and for every primary word with at most two failures, we test the following necessary conditions independently. This deliberately allows more word combinations than the preceding test.

For a relation $T$ replace $S$ by
\[
 S_T=\{A_{\pi(i)}x:x\in X,\ i\in T\}.
\]
The possible $y$ remain in $D$ and every $z\notin S_T$ has zero contraction. Among $y\in D$ repeat the three tests defining $D$ with $S_T$ replacing $S$, relaxing the second to require only that the exterior vertex collect at least three eligible edges. Denote the retained set by $D_T$. This remains necessary even if a vertex exterior to $S_T$ belongs to the original $S$.

For any $i\in T$ with $\alpha_i=1$, take $z=A_{\pi(i)}x$. If this occurrence of $z$ is unique in the listing of $S_T$, test
\[
                  h\in\langle h_j:B_jz\in D_T\rangle .
\]
Failure forces the relation to be expensive. For each of the 90 cases, the verifier finds a fixed-color vertex at which \emph{every} remaining primary word forces three disjoint expensive relations. That contradicts the weight budget and completes the linked-triple proof.

\section{Exact local product expansion at unequal ranks}\label{app:product}
Write $P,Q$ for binary linear codes of common length $D$, with generator columns $p_i$ and $q_j$. For a nonzero matrix
\[
 M\in P\boxplus Q^\perp
 = P\otimes\mathbb F_2^D + \mathbb F_2^D\otimes Q^\perp,
\]
let $\ell(M)$ minimize the total number of nonzero coded columns and coded rows in a decomposition. Define $\kappa(P,Q^\perp)$ as the minimum of $\mathrm{wt}(M)/(D\ell(M))$. For a strict inequality convention take the supremum. Transposition exchanges the two component codes.

\textbf{Interpolation with omissions.}
Put $s=\mathrm{wt}(M)-\ell(M)$. For any set $T$ of fewer than $d(P)$ nonzero rows,
\[
 s\ \ge\ \sum_{i\in T}(\mathrm{wt}(M_{i,*})-1).
\]
Indeed, the coordinates outside $T$ contain an information set $I$ of $P$, since restriction to those coordinates is injective. Choose $I$ greedily, taking the coordinates of zero rows first. Interpolate each column of $M$ into $P$ from its entries on $I$. Subtracting the interpolation leaves rows in $Q^\perp$, since interpolation fixes the original coded columns and takes linear combinations of the original coded rows. Every zero row stays zero by the greedy choice. This uses at most one column per nonzero entry on $I$ and at most one row per occupied index outside $I$, proving the inequality. In particular $s\ge0$. The transpose gives the corresponding column inequality, with $d(Q^\perp)$ in place of $d(P)$.

\textbf{Syndrome maps.}
Membership in the sum is equivalent to existence of a linear map $L$ satisfying
\[
                       Lp_i=\sum_j M_{ij}q_j .
\]
Contracting the coded rows gives zero and contracting the coded columns gives such a map. Conversely, choose a linear lift of $\operatorname{im}L$ through the surjection with columns $q_j$. Applying this lift to each $Lp_i$ produces a matrix with columns in $P$, leaving residual rows in $Q^\perp$. Lifting through a basis of the $q_j$ shows $\ell(M)\le D+\dim Q$.

When $d(P),d(Q^\perp)\ge2$, $s=0$ forces a partial permutation by both omission inequalities. Conversely, any nonempty partial permutation in the sum attains $s=0$, since covering its entries requires at least its weight in lines. If both generator lists are projective, meaning all columns within each list are nonzero and distinct, this gives a criterion for $\kappa=1/D$. Some nonzero linear map must carry the first list into zero and distinct members of the second, allowing repetitions only at zero.

\paragraph{Criterion for the obstruction.} With projective columns and both line distances at least two, the constant is strictly greater than $1/D$ exactly when no nonempty partial permutation lies in the sum. Testing the two orders $(P,Q)=(U,W),(W,U)$ covers both CSS types. Unequal dimensions by themselves do not prevent a partial permutation.

\subsection{Sharp value for the degree-14 pair}
Let $U$ have columns $1,\dots,14$. Use
\[
 W=\{1,2\}\cup\{16+x:x\in\mathbb F_2^4\setminus B\},
 \qquad B=\{0,4,8,15\},
\]
with integers denoting binary vectors and sums of vectors denoting bitwise XOR. This description treats each column set up to permutation. We claim
\[
 \boxed{\displaystyle
 \min\{\kappa(U,W^\perp),\kappa(U^\perp,W)\}=\frac1{13}.}
\]

First note a collision property of $W$. For each nonzero five-bit $k$ there is a pair of columns differing by $k$, and at least two disjoint such pairs if $k\notin W$. For $k$ with high bit zero, the twelve high columns meet their translate in at least eight points, giving four pairs. For $k=16+x$ consider the partners of $1,2$, namely $16+(x+1),16+(x+2)$. Here the additions inside parentheses are XOR. No two elements of $B$ differ by $1,2$ or $3$. Hence at least one partner is present, and both are present if $x\in B$.

Take $(P,Q)=(U,W)$ or $(W,U)$. We have $d(P)\ge6$ and $d(Q^\perp)\ge3$. If $s\ge2$, then $\ell(M)\le19$ gives $\mathrm{wt}(M)/\ell(M)\ge21/19>14/13$. If $s\le1$, then at most one row and at most one column can have weight two, and none can have larger weight. The nonzero rows are exactly the $t$ indices with $Lp_i\ne0$, by projectivity of $Q$. At least $t-2$ distinct singleton images occur, so $t-2\le2^h-1$ for $h=\operatorname{rank}L\ge1$. Ranks $1,2,3$ are impossible. For rank one we have $t\ge6$. For rank two the three nonzero words in the corresponding two-dimensional subcode of $P$ count each active coordinate twice, giving $t\ge9$. For rank three the kernel has at most three nonzero points, giving $t\ge11$. These bounds all contradict the singleton count.

Thus $h=4$. For $P=U$ we would have $t=14$ and at least twelve columns of $W$ in a linear hyperplane, contradicting its minimum distance. For $P=W$ the kernel has one nonzero point $k$. The collision property excludes $s=0$, since equal nonzero images cannot be represented by a partial permutation. Now $s=1$ gives the desired ratio unless $\ell(M)\ge14$. In that case $\mathrm{wt}(M)\ge15$, forcing fourteen active rows with one doubleton. Hence $k\notin W$. Among the two disjoint colliding pairs at least one consists of singleton rows, which must be identical. The thirteen singleton images span the image of $L$, since deleting the doubleton row leaves a spanning list in $P$ by $d(P)>1$. Choose an image basis among them including the repeated singleton. Lift through these four singleton positions. This uses four coded columns and agrees with at least five entire rows, giving $\ell(M)\le4+14-5=13$, a contradiction.

Finally in the direction $(P,Q)=(W,U)$ project modulo $17$ by sending $16+x$ to $x+1$ and fixing the low four-bit vectors. Compose with the linear shear that toggles the low bit whenever the bit of value two is set. The images are zero at $17$ and the nonzero vectors except $5,9,15$, with $3$ occurring twice. Use the indicated singleton of $U$ for each nonzero image, except for one copy of $3$, which is represented by the two entries $5,6$. This has weight fourteen and contains a matching of size thirteen, choosing $5$ on that row. The syndrome map proves membership and the matching forces $\ell(M)\ge13$, proving sharpness.

\section{Optimal designed rate at degree fourteen}\label{app:rate}
Write $r=\dim C_A$ and $s=\dim C_B^\perp$. Subtracting the row counts before removing dependencies gives
\[
 R_{\rm des}=1-\frac{2r(14-s)+2(14-r)s}{196}
             =\frac{(14-2r)(14-2s)}{196}.
\]
Suppose all four local distances are at least three. The generator columns of each component and its dual are then distinct and nonzero, so $4\le r,s\le10$. For positive designed rate we can dualize both components if necessary so that $4\le r,s<7$. This exchanges the two local sums and preserves the smaller $\kappa$. At $(4,4)$ the two low-dimensional lists are permutation-equivalent by a basis change moving the missing column. A permutation matrix then gives $\kappa=1/14$. Therefore
\[
       \kappa>1/14\quad\Longrightarrow\quad R_{\rm des}\le 6/49 .
\]
The bound is attained here. It is a statement about the rate formula above. The actual dimension includes the 86 dependencies established in Section~\ref{sec:instance}.

\subsection{A sharper local optimum at ranks four and five}
At these ranks $d(U)=7$. For any projective rank-five list $V$ with $d(V)\ge6$, the following check shows $d(V)=6$ and the smaller product-expansion constant with $U$ is either $1/14$ or $1/13$. Thus our example also maximizes this constant subject to the stated local distances at the optimal designed rate. Interchanging the low-dimensional lists only transposes and exchanges the two sums.

Let $z$ range over the 31 nonzero weights, with multiplicity. Distinct columns are pairwise independent under a random functional, so $\sum z=224$ and $\sum z^2=1680$. If all weights were 6 through 9 then $\sum(z-6)(z-9)=-6$ would force three weights in $\{7,8\}$. The first moment now gives one 7, two 8s and eleven 9s. Twelve odd weights are impossible since parity is a linear functional, giving either zero or sixteen odd words.

Normalize a largest word to the high bit. The $t\le4$ columns below 16 have, up to an invertible basis change on the other four bits, the following possibilities.
\[
 \varnothing,\ (1),\ (1,2),\ (1,2,3),\ (1,2,4),\
 (1,2,3,4),\ (1,2,4,7),\ (1,2,4,8).
\]
Indeed, at size four the possibilities are a dependent triple, a minimal four-term dependence or independence. From the sixteen high columns delete any $t+2$. Check the minimum and maximum weights, retaining minimum at least six and maximum $14-t$. The 35,260 lists tested give 120, 64 and 96 survivors of maximum weight 14, 12 and 10 respectively. These counts precede removal of equivalent lists.

In the affine case of maximum 14, quotient by an omitted high vector to send the fourteen columns to distinct nonzero four-bit values. This realizes a permutation after basis change. Otherwise the verifier checks that a column occurs as a difference exactly once, every column occurs at least once, and every missing nonzero vector at least twice. Appendix~\ref{app:product} gives the lower bound $1/13$. For the upper bound project along a column occurring once as a difference. This gives one zero, one repeated image $v$ and twelve distinct nonzero images. Choose a missing image $a$ and a second missing image other than $a+v$ to be the omitted column of $U$ after basis change. Replace one $v$ by $a$ and $a+v$. The resulting fourteen entries contain a matching of size thirteen, proving sharpness.

\subsection{An equal-rank comparison on the same complex}
In the generator order of Section~\ref{sec:instance}, take
$(1,2,2,1,3,4,4,3,5,5,6,7,6,7)$ for $U$ and swap zero-based
entries $2$ and $4$ for $W$. Both ranks are three.
The repeated columns give $d(U^\perp)=d(W^\perp)=2$, outside
the hypotheses of the designed-rate bound.

Taking $T=\varnothing$ in the interpolation argument of
Appendix~\ref{app:product} gives $\kappa\ge1/14$.
After permuting coordinates the local sum is
$U\otimes\F^{14}+\F^{14}\otimes U^\perp$.
It contains the identity matrix, which is orthogonal to
$U^\perp\otimes U$. Covering its diagonal requires at least
fourteen lines, so $\kappa=1/14$.
The two check matrices
each have rank $161{,}535$, leaving $156{,}738$ logical qubits.
The alternating label word $(0,3)^9$ gives two logical cycles of
weight 18 meeting at one qubit. The separate check
\texttt{python3 -IB verify\_baseline.py} excludes lighter logical
operators of both types. Its module documentation gives the reduction.

\clearpage
\pdfbookmark[1]{References}{references}

\end{document}